\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{xcolor}
\definecolor{links}{RGB}{24,61,106}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\NP}{\mathsf{NP}}

\newcommand{\PSamp}{\mathsf{PSamp}}
\newcommand{\HeurBPP}{\mathsf{HeurBPP}}
\newcommand{\HeurPpoly}{\mathsf{HeurP}/\mathrm{poly}}
\newcommand{\TFNP}{\mathsf{TFNP}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\negl}{\mathrm{negl}}
\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\bits}{\{0,1\}}
\newcommand{\succI}{\operatorname{succ}}
\newcommand{\AvgIso}{\mathrm{AvgIso}}
\newcommand{\SAvgIso}{\mathrm{SolvedAvgIso}}
\newcommand{\Obf}{\mathcal O}
\newcommand{\one}{\mathbf 1}
\hypersetup{pdftitle={Average-Case Witness Isolation I},pdfauthor={Sebastian Ben Daniel}}
\title{\textbf{Average-Case Witness Isolation I:\\One-Way Functions, Obfuscated Flats, and Count Estimation}}
\author{Sebastian Ben Daniel\\Ben-Gurion University of the Negev}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
A pruning procedure for witness isolation receives a circuit $H$ with at least one satisfying assignment and returns a circuit whose satisfying assignments are a subset of those of $H$; it succeeds when exactly one assignment survives. We study isolation \emph{on average} over polynomial-time samplable ensembles of circuits, and ask how the best achievable success probability relates to one-way functions and to the average-case complexity of $\mathsf{NP}$.

Searching gives isolation, so average-case easiness gives isolation with probability $1-1/\mathrm{poly}$. If there are no infinitely-often one-way functions secure against uniform algorithms, this holds for every \emph{solved} ensemble, whose sampler also outputs a witness; the same is true with circuit families in place of uniform algorithms, both as adversaries and as isolators. Under $(\mathsf{NP},\mathsf{PSamp})\subseteq\mathsf{HeurBPP}$ it holds for every ensemble. In the other direction:
\begin{itemize}
\item From injective one-way functions we construct a solved samplable ensemble with at most $n^c$ solutions on which every polynomial-size isolator succeeds with probability at most $4/(c\log_2 n)+\mathrm{negl}(n)$. By Valiant--Vazirani this is optimal up to a constant factor: on instances with at most $n^c$ solutions, hashing isolates with probability at least $3/(16(c\log_2 n+1))$, so no such ensemble forces a smaller threshold.
\item From indistinguishability obfuscation (perfectly correct, as in the standard definition) and a pseudorandom generator, both secure against size $2^d\mathrm{poly}(n)$, an obfuscated random affine flat of hidden dimension at most $d$ is a solved samplable affine ensemble with optimal isolation probability $\Theta(1/d)$: every instance has an affine solution set and a valid witness. With polynomial security this gives $\Theta(1/(K\log n))$ for every constant $K$, from any one-way function. With exponential security, Valiant--Vazirani's $\Theta(1/n)$ is optimal on a single samplable ensemble. Under polynomially secure iO this yields a dichotomy with two complementary cases, in which adversaries and isolators come from the same class, uniform algorithms or circuit families. If infinitely-often one-way functions do not exist, every solved ensemble is isolated with probability $1-1/\mathrm{poly}$ at all large lengths. If they exist, then for every constant $K\ge16$ a solved affine ensemble keeps every efficient isolator below $8/(K\log_2 n)$ at infinitely many lengths $n$. If one-way functions exist, it does so at all large lengths $n$; for this the ensemble is defined at every length, by padding an obfuscated flat on $3\lfloor n/3\rfloor$ variables with at most two variables that are fixed to zero. For uniform algorithms the first case is equivalent to average-case symmetry of information for $\mathrm{pK}^t$.
\item We prove a distributional version of the minimax transfer behind the worst-case theorems: success $p$ on a stage-mixed product ensemble built from two samplable ensembles yields a nondeterministic distinguisher with advantage about $p/2$. Assume a generator that is computable in uniform polynomial time and secure against polynomial-size nondeterministic circuits. This is a uniform variant of Rudich's super-bit conjecture; the conjecture as stated allows a nonuniform generator and is not known to suffice here, because our samplers are uniform and must evaluate the generator. Under this assumption, for every $\varepsilon>0$ there is a solved samplable ensemble on which every efficient isolator succeeds with probability at most $N^{-1+\varepsilon}$, so Valiant--Vazirani is optimal on average up to a factor $N^{\varepsilon}$, without obfuscation or injectivity.
\item Unconditionally, on random affine flats given in the clear, every isolator that accesses the circuit as an oracle with $2^{n/4}$ queries succeeds with probability $O(1/n)$, while reading the circuit gives success $1$. Under the assumptions of the second item, obfuscating these flats removes this gap up to a constant factor.
\item For uniform isolators that intersect $\operatorname{Sol}(H)$ with a filter chosen from a polynomial menu of arbitrary sets, success $N^{-1+\varepsilon}$ on every solved samplable ensemble implies $(\mathsf{NP},\mathsf{PSamp})\subseteq\mathsf{HeurBPP}$. In particular, for \emph{count-estimating} isolators, which return $H\wedge[h(x)=0^{\kappa(H)}]$ for a pairwise-independent hash $h$ and an arbitrary efficient $\kappa$, success $N^{-1+\varepsilon}$ on every samplable ensemble of satisfiable circuits on $N$ variables, for any fixed $\varepsilon>0$, implies $(\mathsf{NP},\mathsf{PSamp})\subseteq\mathsf{HeurBPP}$. Since Valiant--Vazirani is count-estimating and succeeds with probability $\Omega(1/N)$ on every input, it is optimal on average among count-estimating isolators up to a factor $N^{o(1)}$, unless $\mathsf{NP}$ is easy on average.
\end{itemize}
From injective one-way functions alone we also obtain solved affine ensembles that defeat isolation beyond $O(1/\log N)$, without obfuscation. Without injectivity, success $1-N^{-\alpha}$ by uniform isolators on all solved ensembles is equivalent to uniform search on them and is excluded by every one-way function, and one-way functions with arbitrary fibers that are hard for size $2^{s^\theta}$, for some $\theta>1/2$, give solved ensembles, affine with high probability, that defeat isolation at success $o(1/\log N)$ at infinitely many lengths. For a single sampler, symmetry of information for the pair of coins and instance gives search on that sampler's ensemble.

A companion paper studies unrestricted pruners on general ensembles: partial results towards the statement that average-case isolation makes $\mathsf{NP}$ easy on average, and oracles that limit how it can be proved.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}
Valiant and Vazirani~\cite{VV} showed how to thin the satisfying assignments of a circuit to exactly one, with probability $\Omega(1/n)$ on $n$ variables, without finding any of them. Whether this probability can be improved has a worst-case answer. Dell, Kabanets, van Melkebeek and Watanabe~\cite{DKMW} showed that success $2/3+1/\poly$ implies $\NP\subseteq\mathsf P/\poly$ and that black-box isolation cannot beat $O(1/n)$. Recent work pushed the threshold for unlikely consequences down to inverse-polylogarithmic success~\cite{constant,explicit,BDstoc}, inverse-linear success under obfuscation~\cite{BDobf}, and polynomially better success~\cite{BDflag}.

All of these results are worst-case: the isolator must succeed on \emph{every} input. This paper asks what isolation is worth when it only has to succeed \emph{on average} over a samplable distribution of inputs. Average-case questions about $\NP$ split along Impagliazzo's worlds~\cite{Imp95}, and isolation turns out to split the same way. On ensembles whose sampler also outputs a witness, isolation is governed by one-way functions. On general ensembles, it is governed by the average-case complexity of $\NP$. This first part treats solved ensembles and one-way functions, and general ensembles for restricted classes of isolators. The companion paper~\cite{PartII} treats unrestricted pruners on general ensembles.

\subsection{Setting}
A \emph{circuit ensemble} $D=(D_n)$ is sampled in probabilistic polynomial time and outputs circuits $H$ on $n$ inputs with $\Sol(H)\ne\emptyset$. It is \emph{solved} if the sampler also outputs some $w\in\Sol(H)$, which the isolator does not see. An isolator $I$ maps $H$ to a circuit $I(H;\rho)$ with $\Sol(I(H;\rho))\subseteq\Sol(H)$, and
\[
\succI_I(D,n)=\Pr_{H\sim D_n,\ \rho}\bigl[\,|\Sol(I(H;\rho))|=1\,\bigr].
\]
$\AvgIso(p)$ states that every samplable ensemble has a polynomial-time isolator with $\succI_I(D,n)\ge p(n)$ at all large $n$; $\SAvgIso(p)$ is the same over solved ensembles. Two facts frame the question. Search implies isolation: once a witness $w$ is known, $H\wedge[x=w]$ succeeds. And Valiant--Vazirani succeeds with probability $\Omega(1/n)$ on \emph{every} input. So the interesting thresholds lie between $1/n$ and $1/\mathrm{polylog}(n)$, and every non-trivial statement goes from isolation to something stronger.

The research program behind this paper proposes three conjectures:
\begin{conjecture}[A]\label{conj:A}
For every fixed $a>0$: one-way functions exist iff $\SAvgIso(1/(\log n)^a)$ fails.
\end{conjecture}
\begin{conjecture}[B]\label{conj:B}
For every fixed $a>0$: $\AvgIso(1/(\log n)^a)$ holds iff $(\NP,\PSamp)\subseteq\HeurBPP$.
\end{conjecture}
\begin{conjecture}[C]\label{conj:C}
Average-case symmetry of information for $\mathrm{pK}^t$ gives $\SAvgIso(\Omega(1))$ on affine ensembles.
\end{conjecture}
Conjecture~A can be read with uniform algorithms or with circuit families, as adversaries of the one-way function and as isolators. Each result below says which reading it concerns.

The hard direction of Conjecture~B, from isolation to average-case easiness, has two halves~\cite{PartII}. The \emph{cryptographic half} (B1) states that $\AvgIso(p)$ implies that one-way functions do not exist. The \emph{Pessiland half} (B2) states that $\AvgIso(p)$, together with the nonexistence of one-way functions, makes every samplable total search problem easy on average. A solved ensemble is in particular a samplable ensemble, so $\AvgIso(p)$ implies $\SAvgIso(p)$. Hence a solved ensemble on which no efficient isolator exceeds success~$p$ refutes $\AvgIso(p')$ for every $p'$ that exceeds $p$ at infinitely many lengths, and the upper bounds of this paper that follow from cryptographic assumptions are instances of (B1), with the one-way function replaced by the assumption in question.

\subsection{Results}
The results are organized by the three conjectures and are listed in Table~\ref{tab:A}. In the table $q$ is an arbitrary polynomial, $N$ or $n$ is the number of variables, and upper bounds on success hold for every polynomial-size isolator at all large lengths unless stated otherwise. Where a construction produces instances only at some lengths, the ensemble is extended to all lengths by padding with variables that are fixed to zero, and the bound carries over (Lemma~\ref{lem:pad}).

\begin{table}[!tbp]
\centering\small
\renewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.12\textwidth}@{}}
\toprule
Assumption or isolator class & Success level & What holds at this level & Where\\
\midrule
No infinitely-often OWF for a class $\mathcal C$ & $1-1/q$ & achieved on every solved ensemble by search, with an isolator in $\mathcal C$ & Prop.~\ref{prop:A-easy}\\
At most $n^c$ solutions & $3/(16(c\log_2n+1))$ & achieved on every such instance by Valiant--Vazirani & Prop.~\ref{prop:floor}\\
Injective OWF & $4/(c\log_2n)+\negl(n)$ & not exceeded on a solved ensemble with at most $n^c$ solutions & Thm.~\ref{thm:main}\\
iO and a PRG secure against size $2^d\poly$ & $8/d$ & not exceeded on obfuscated random flats, which are affine; $0.28/(d+1)$ is achieved & Thm.~\ref{thm:io}, Cor.~\ref{cor:io-all}\\
Uniform super-bit assumption (a uniform generator, not Rudich's conjecture as stated) & $N^{-1+\varepsilon}$ & not exceeded on a solved ensemble & Cor.~\ref{cor:superbits}\\
Injective OWF & $2/(A\log_2N)$, any $A$ & not exceeded on a solved affine ensemble, without obfuscation & Cor.~\ref{cor:affineinj}\\
One-way permutation, relativizing proofs & $1/(\log N\log^\ast N)$ & cannot be excluded: an oracle has a one-way permutation and isolation at this level & \cite{PartII}\\
OWF with estimable fiber sizes & $O(1/\log N)$ & not exceeded on a solved ensemble that is affine with high probability & Prop.~\ref{prop:regular}\\
Any OWF & $1-N^{-\alpha}$ & fails for uniform isolators on some solved ensemble; at this level equivalent to uniform search & Thm.~\ref{thm:high}, Cor.~\ref{cor:highA}\\
OWF hard for size $2^{s^\theta}$, $\theta>\max\{\frac12,\frac a{a+1}\}$ & $o((\log N)^{-a})$ & not exceeded, at infinitely many arities, on a solved ensemble that is affine with high probability; arbitrary fibers, no obfuscation & Thm.~\ref{thm:subexp}\\
Black-box isolators with $q$ queries, no assumption & $\frac2{d+1}+2q2^{2d-n}$ & not exceeded on random flats given in the clear, where reading the circuit gives success $1$ & Thm.~\ref{thm:bb}\\
\midrule
$(\NP,\PSamp)\subseteq\HeurBPP$ & $1-1/q$ & achieved on every samplable ensemble & Prop.~\ref{prop:B-easy}\\
Count-estimating isolators & $N^{-1+\varepsilon}$ & if achieved on every samplable ensemble, then $(\NP,\PSamp)\subseteq\HeurPpoly$ & Thm.~\ref{thm:ce}\\
Isolators with filters from a polynomial menu & $N^{-1+\varepsilon}$ & if achieved on every solved ensemble, then $(\NP,\PSamp)\subseteq\HeurBPP$ & Thm.~\ref{thm:menu}\\
\midrule
Symmetry of information for $\mathrm{pK}^t$ & $1-1/q$ & achieved on every solved ensemble (Conjecture~C, global form) & Cor.~\ref{cor:C}\\
Polynomially secure iO & $\frac1{\log_2n}$ on affine ensembles, $\Omega(1)$, $1-\frac1\poly$ & for uniform isolators and adversaries, each level, required at all large lengths, is equivalent to the absence of infinitely-often OWFs and to symmetry of information & Thm.~\ref{thm:dichotomy}\\
Symmetry of information with probability $\gamma$ for one sampler & search with probability $\gamma-1/q$ & achieved on that sampler's ensemble (Conjecture~C, local form) & Thm.~\ref{thm:localC}\\
\bottomrule
\end{tabular}
\caption{The results of this paper. The first block concerns solved ensembles (Conjecture~A), the second general ensembles (Conjecture~B, for restricted isolators), and the third symmetry of information (Conjecture~C). In the first row $\mathcal C$ is the class of uniform algorithms or the class of circuit families.}\label{tab:A}
\end{table}

\subsubsection*{Conjecture A: solved ensembles and one-way functions}

\paragraph{The easy direction and a floor (Section~\ref{sec:easy}).} If no infinitely-often one-way function secure against uniform algorithms exists, then $\SAvgIso(1-1/q)$ holds for every polynomial $q$; if none secure against circuit families exists, the same holds with isolators that are circuit families (Proposition~\ref{prop:A-easy}). If every instance has at most $n^c$ solutions, Valiant--Vazirani isolates with probability at least $3/(16(c\log_2 n+1))$ (Proposition~\ref{prop:floor}). So the threshold $1/(\log n)^a$ with $a>1$ can only be forced by ensembles with superpolynomially many solutions, which is precisely where success stops being efficiently testable.

\paragraph{Injective one-way functions (Section~\ref{sec:planted}).}
\begin{theorem}[informal version of Theorem~\ref{thm:main}]
If injective one-way functions exist, then for every $c\ge1$ there is a solved samplable ensemble with at most $n^c$ solutions per instance on which every polynomial-size isolator succeeds with probability at most $4/(c\log_2 n)+\negl(n)$.
\end{theorem}
The instance is an OR of $n^c$ entries $[f(x)=y_i\wedge\langle x,s_i\rangle=\beta_i]$, with the Goldreich--Levin bit flipped outside a hidden planted set $T$ whose density scale is uniform over $\log_2 n^c$ dyadic values. A hybrid argument moves to an experiment where $T$ is chosen after the isolator has answered, and a counting lemma bounds that experiment. Together with Proposition~\ref{prop:A-easy}, this proves the threshold form of Conjecture~A for all $a\le1$, with circuit families as adversaries and as isolators, up to the gap between injective one-way functions and infinitely-often one-way functions (Corollary~\ref{cor:A}).

\paragraph{Obfuscated random flats (Section~\ref{sec:io}).} Let $\mathcal E_d$ output an obfuscation of the membership circuit of a uniformly random affine flat of uniformly random dimension $m\le d$. Indistinguishability obfuscation is taken with perfect correctness, as in the standard definition~\cite{BGI01,GGHRSW13}. Every instance of $\mathcal E_d$ then has the hidden flat as its solution set, and the sampler's witness is valid (Proposition~\ref{prop:flats-floor}). Remark~\ref{rem:corr} treats obfuscators with a negligible correctness error.
\begin{theorem}[informal version of Theorem~\ref{thm:io}]
If iO and a pseudorandom generator are secure against size $2^d\poly(n)$, then every polynomial-size isolator succeeds on $\mathcal E_d$ with probability at most $8/d$, while guessing the dimension and adding random affine equations achieves $0.28/(d+1)$.
\end{theorem}
The proof makes the obfuscation barrier of~\cite{BDobf} average-case. Only gadgets built from \emph{unsatisfiable} sources use the isolator's guarantee, and on those the solution set is the planted flat, which can be enumerated. Injectivity is no longer needed, because a satisfiable source is detected by any one of its hash restrictions. Under polynomially secure iO, the hard direction of Conjecture~A holds on affine ensembles for $a\le1$ from any one-way function. If the iO and a pseudorandom generator have quasi-polynomial security, its conclusion holds for every $a$, and with exponential security Valiant--Vazirani is optimal on average up to a constant factor (Corollary~\ref{cor:io}). The circuits of $\mathcal E_d$ have $3v$ variables. At a length that is not a multiple of three, one or two further variables are added and fixed to zero, and all bounds carry over (Lemma~\ref{lem:pad} and Corollary~\ref{cor:io-all}).

\paragraph{A distributional transfer and generators secure against nondeterminism (Section~\ref{sec:dtransfer}).} The worst-case theorems run the pruner on products of blocks whose slots come from two minimax distributions. We observe that this argument becomes distributional once the stages of its hybrid are mixed into one ensemble, because its test only asks whether some retained point lies in a prescribed slot, never whether the output is unique. Theorem~\ref{thm:dtransfer} shows: if an isolator succeeds with probability $\sigma$ on the stage-mixed product $\Pi_t(\mu_0,\mu_1)$ of two samplable ensembles, one unsatisfiable and one satisfiable, then a nondeterministic circuit accepts $\mu_0$ more often than $\mu_1$ by $((t+1)\sigma-2)/(2t)$. For uniform isolators the distinguisher is a public-coin Arthur--Merlin protocol.

Generators that are secure against nondeterministic distinguishers were introduced by Rudich~\cite{Rudich97}, who called them super-bits. Rudich's super-bit conjecture allows the generator to be computed by a nonuniform circuit family. Our samplers are uniform algorithms and have to evaluate the generator, so on this point we need more than the conjecture provides. We call $G:\bits^\ell\to\bits^{2\ell}$ a \emph{uniform super-generator} if it is computable in uniform polynomial time and every polynomial-size nondeterministic circuit accepts a uniform string with probability at most negligibly larger than it accepts an output of $G$. The \emph{uniform super-bit assumption} states that a uniform super-generator exists. It asks for uniform computability, which Rudich's conjecture does not, and for superpolynomial hardness only, where Rudich's conjecture asks for hardness $2^{\ell^{\Omega(1)}}$; so neither statement is known to imply the other, and both follow from Rudich's conjecture for a uniformly computable generator. Section~\ref{sec:dtransfer} gives the definitions.
\begin{theorem}[informal version of Corollary~\ref{cor:superbits}]
Under the uniform super-bit assumption, for every $\varepsilon>0$ there is a solved samplable ensemble on $N$ variables on which every polynomial-size isolator succeeds with probability at most $N^{-1+\varepsilon}$. If the generator is secure against nondeterministic circuits of size $2^{\ell^{b}}$, for a rational constant $b\in(0,1]$, the bound is $O((\log N)^{2/b}/N)$.
\end{theorem}
So the conclusion of the hard direction of Conjecture~A holds at every threshold, and so does that of the cryptographic half of Conjecture~B, under one assumption that is stronger than the existence of one-way functions but involves neither obfuscation nor injectivity. Under Rudich's conjecture as stated, with a nonuniform generator, the same proof bounds isolation only on families of distributions that are sampled by polynomial-size circuits; these are not samplable ensembles in our sense, and the conjectures are not addressed. Remark~\ref{rem:worlds} explains why the same transfer says nothing in Pessiland.

\paragraph{Affine ensembles without obfuscation, and a sharp barrier (Section~\ref{sec:dtransfer}).} Lemma~\ref{lem:dettransfer} replaces the nondeterministic test of Theorem~\ref{thm:dtransfer} by an ordinary test of size $2^t$ when the satisfiable side is solved, which gives solved \emph{affine} ensembles with success $O(1/\log N)$ from injective one-way functions, without obfuscation (Corollary~\ref{cor:affineinj}). The companion paper~\cite{PartII} shows that the threshold $1/\log N$ of this corollary is sharp for relativizing arguments, even from one-way permutations: relative to an oracle there is a one-way permutation and every samplable ensemble is isolated with probability $\Omega(1/(\log N\log^\ast N))$.

\paragraph{One-way functions without injectivity (Section~\ref{sec:general}).} Hashing replaces injectivity when fiber sizes can be estimated (Proposition~\ref{prop:regular}). A pruner with success $1-N^{-\alpha}$ on solved ensembles provides such estimates for any function, so every one-way function rules out $\SAvgIso(1-N^{-\alpha})$ (Theorem~\ref{thm:high}), and at this level isolation of solved ensembles is equivalent to uniform search on them (Corollary~\ref{cor:highA}). Under subexponential hardness with exponent above $1/2$, arbitrary fibers are handled at the threshold of Conjecture~A for $a\le1$, at infinitely many arities, on ensembles that are affine with high probability and without obfuscation (Theorem~\ref{thm:subexp}).

\paragraph{Black-box isolators (Section~\ref{sec:bb}).} Let $\mathcal F_d$ output the plain equations $Ax=c$ of a uniform affine flat of uniform dimension $m\le d$. Theorem~\ref{thm:bb} shows that every isolator that queries $H$ as a membership oracle, at most $q$ times, succeeds on $\mathcal F_d$ with probability at most $2/(d+1)+2q2^{2d-n}$. For $d=n/3$ this is $O(1/n)$ against $2^{n/4}$ queries, while Gaussian elimination isolates with certainty. So the worst-case black-box barrier of~\cite{DKMW} holds on average too, unconditionally, and on an ensemble that is trivial for isolators that read the circuit. Theorem~\ref{thm:io} says that obfuscating the same ensemble makes every efficient isolator black-box in effect.

\subsubsection*{Conjecture B: general ensembles and restricted isolators}

\paragraph{The easy direction (Section~\ref{sec:easy}).} If $(\NP,\PSamp)\subseteq\HeurBPP$, then $\AvgIso(1-1/q)$ holds (Proposition~\ref{prop:B-easy}), by a self-contained samplable version of the Valiant--Vazirani search-to-decision reduction.

\paragraph{Restricted isolators (Sections~\ref{sec:ce} and~\ref{sec:menu}).} Call an isolator \emph{count-estimating} if it outputs $H\wedge[h(x)=0^{\kappa(H)}]$ with $h$ pairwise independent and $\kappa$ any probabilistic polynomial-time function of the circuit. This class contains Valiant--Vazirani and every isolator that first estimates the number of solutions and then hashes.
\begin{theorem}[informal version of Theorem~\ref{thm:ce}]
Fix $\varepsilon>0$. If for every samplable ensemble of satisfiable circuits on $N$ variables some count-estimating isolator succeeds with probability $N^{-1+\varepsilon}$, then $(\NP,\PSamp)\subseteq\HeurPpoly$.
\end{theorem}
Valiant--Vazirani is itself count-estimating and succeeds with probability $\Omega(1/N)$ on every input. So the threshold is sharp up to $N^{o(1)}$: beating Valiant--Vazirani by a polynomial factor on average, with a count-estimating isolator, already makes $\NP$ easy on average for circuits. This is an average-case counterpart of the worst-case theorem that polynomially better isolation collapses the polynomial hierarchy~\cite{BDflag}.
A tensor gadget with super-increasing block sizes turns any count estimate in the success window into the full satisfiability vector of $\Theta(\log n)$ independent instances. A direct-product lemma with Holenstein's optimal hard-core density, and hardness amplification inside $\NP$, then finish the proof. This proves the hard direction of Conjecture~B, with a nonuniform conclusion, for count-estimating isolators at every threshold above the Valiant--Vazirani level, not only at $1/\mathrm{polylog}(n)$. Theorem~\ref{thm:menu} gives the uniform conclusion $(\NP,\PSamp)\subseteq\HeurBPP$ for the larger class of isolators that intersect with any filter from a polynomial menu.

\paragraph{Unrestricted pruners: the companion paper.} For pruners that may use the circuit in any way, the hard direction of Conjecture~B is open. The companion paper~\cite{PartII} shows that it is equivalent to one implication, from isolation at level $p$ to search for unique witnesses at level $p$. It proves the nonuniform conclusion for total relations with unique witnesses at success $c_0/\log N$, and for all promise-true problems under several restrictions on how a pruner may fail. It also constructs oracles relative to which perfect isolation coexists with hard uniform search, and isolation at any threshold $p(N)\to0$ with search that is hard for circuits, so that at these levels the conjecture has no relativizing proof, and none that algebrizes.

\subsubsection*{Conjecture C: symmetry of information}

\paragraph{The global form (Section~\ref{sec:C}).} With the result of Hirahara, Ilango, Lu, Nanashima and Oliveira~\cite{HILNO23}, the easy direction of Conjecture~A gives Conjecture~C in its global form (Corollary~\ref{cor:C}). Combining Theorem~\ref{thm:io} with the easy direction gives a dichotomy under polynomially secure iO (Theorem~\ref{thm:dichotomy}). Its two cases are complementary, and in both of them adversaries and isolators come from the same class, uniform algorithms or circuit families. If infinitely-often OWFs do not exist, every solved ensemble is isolated with probability $1-1/q$ at all large lengths. If they exist, then for every constant $K\ge16$ every efficient isolator falls below $8/(K\log_2n)$ on an obfuscated flat ensemble $\mathcal E^K$ at infinitely many lengths $n$, and at all large lengths $n$ if OWFs exist. The ensemble $\mathcal E^K$ is defined at every length: its instance on $n$ variables is an obfuscated flat on $3\lfloor n/3\rfloor$ variables, padded with the remaining $n-3\lfloor n/3\rfloor\le2$ variables, which are fixed to zero. With~\cite{HILNO23} it follows that, for uniform algorithms, the success levels $1/\log_2n$ on solved affine ensembles, $\Omega(1)$ and $1-1/\poly$, each required at all large lengths, are equivalent to the nonexistence of infinitely-often OWFs secure against uniform algorithms and to average-case symmetry of information for $\mathrm{pK}^t$. This proves Conjecture~C in its global form together with its converse, under iO.

\paragraph{One sampler (Theorem~\ref{thm:localC}).} If symmetry of information holds with probability $\gamma$ for the coins of one solved sampler given its instance, then a uniform algorithm finds a witness with probability $\gamma-1/q$. The order of the pair matters: the reversed inequality holds for every sampler (Remark~\ref{rem:order}).
\subsection{Related work}
\paragraph{Isolation.} Besides~\cite{DKMW,VV}, isolation as a tool appears in the search-to-decision reduction of Ben-David, Chor, Goldreich and Luby~\cite{BCGL92} for $(\NP,\text{uniform})$, presented together with the Impagliazzo--Levin extension to samplable distributions~\cite{IL90} in the survey of Bogdanov and Trevisan~\cite{BT06}. There, isolation is a step in a reduction, not a hypothesis. The worst-case threshold line~\cite{constant,explicit,BDobf,BDstoc,BDflag} is the direct predecessor of this paper. Our Section~\ref{sec:io} reuses the balanced gadget, the flag bound and the test-level obfuscation replacement of~\cite{BDobf}, and restates them with proofs.

\paragraph{One-way functions and average-case problems.} One-way functions have been characterized by average-case hardness of meta-complexity problems over samplable distributions~\cite{HILNO23,HiraharaLu24,HiraharaNanashima24,IRS21,LP20}. To our knowledge, isolation has not been studied as an average-case task before. Theorem~\ref{thm:main} adds a task with no reference to Kolmogorov complexity, although it needs injectivity. Liu, Mazor and Pass~\cite{LMP24} derive one-way functions from witness encryption for $\NP$, or from imperfect iO, together with worst-case hardness. Komargodski, Moran, Naor, Pass, Rosen and Yogev~\cite{KMNPRY14} derive them from iO together with worst-case hardness. Theorem~\ref{thm:io} uses iO in the opposite direction, to build hard instances.

\paragraph{Promise-true search.} Pass and Venkitasubramaniam~\cite{PV20} show that an almost-everywhere hard-on-average $\NP$ language gives either one-way functions or a hard-on-average $\TFNP$ problem, so hardness survives the restriction to true statements. The companion paper~\cite{PartII} uses this to restate Conjecture~B as a statement about search.

\paragraph{Approximate counting.} Count-estimating isolators are average-case approximate counters with additive error $O(\log(1/p))$ in $\log_2|\Sol|$. The tensoring in Section~\ref{sec:ce} is the average-case analogue of the classical observation that approximate counting within large factors is as hard as satisfiability. The new ingredients are the window lemma, which handles a small success probability, and the direct-product step.

\section{Preliminaries}\label{sec:prelim}
All circuits have a declared list of $n$ input variables. Probabilities over isolators include their coins. ``Polynomial-size isolator'' means a non-uniform family; hardness statements hold against such families unless they are stated for uniform algorithms.

\paragraph{Conventions.} \emph{Padding} a circuit to $N$ variables adds dummy variables and requires all of them to be zero. So padding preserves $|\Sol(H)|$, and solutions of the padded circuit correspond to solutions of the original one. In the hypotheses $\AvgIso(p)$ and $\SAvgIso(p)$ the sampler and the pruner are uniform probabilistic polynomial-time algorithms. We write $\AvgIso/\poly(p)$ and $\SAvgIso/\poly(p)$ when the pruner may be a polynomial-size family while the samplers stay uniform. Samplers are uniform throughout this paper. Unless a statement says otherwise, upper bounds on the success of isolators are proved against polynomial-size families, as stated above. Theorem~\ref{thm:high}, Corollary~\ref{cor:highA} and the uniform case of Theorem~\ref{thm:dichotomy} concern uniform isolators.

\paragraph{One-way functions.} A one-way function (OWF) is polynomial-time computable and every polynomial-size inverter succeeds with negligible probability at all large lengths. An \emph{infinitely-often} OWF (io-OWF) is hard to invert at infinitely many lengths: for every inverter and every constant $c$ the success probability is at most $n^{-c}$ at infinitely many lengths $n$, and this set of lengths may depend on the inverter. Weak OWFs, which only force failure probability $1/\poly$, amplify to strong ones length by length~\cite{Gol01,Yao82}, in both the standard and the io setting. Goldreich--Levin~\cite{GL89}: if $f$ is one-way, then $\langle r,s\rangle$ is unpredictable from $(f(r),s)$. In particular, $(f(r),s,\langle r,s\rangle)$ and $(f(r),s,1\oplus\langle r,s\rangle)$ are indistinguishable. A distinguisher with advantage $\varepsilon$ gives a predictor with advantage $\varepsilon/2$ and an inverter with success $\poly(\varepsilon/n)$. HILL~\cite{HILL99} builds a pseudorandom generator (PRG) from any OWF. Their construction, with the standard stretching, has for every $k$ a seed length $\ell(k)$, where $\ell$ is an increasing polynomial, and a uniform reduction that turns a distinguisher with advantage $\varepsilon$ at seed length $\ell(k)$ into an inverter for the function on inputs of length $k$, with success probability and running time polynomially related to $\varepsilon$ and $k$.

We also use the uniform versions of these notions, in which inverters and distinguishers are probabilistic polynomial-time algorithms. When the class matters we speak of an OWF or an io-OWF \emph{for} $\mathcal C$, where $\mathcal C$ is the class of probabilistic polynomial-time algorithms or the class of polynomial-size circuit families. The amplification of weak OWFs and the reduction of~\cite{HILL99} preserve both classes.

\paragraph{Average-case classes.} $(\NP,\PSamp)\subseteq\HeurBPP$ means that for every $L\in\NP$, every samplable $D$ and every polynomial $q$, a probabilistic polynomial-time algorithm decides $L$ correctly (with probability $\ge3/4$ over its coins) on all but a $1/q(n)$ fraction of $D_n$, at all large $n$~\cite{BT06}. $\HeurPpoly$ is the same with polynomial-size circuits. Impagliazzo and Levin~\cite{IL90} show that $(\NP,U)\subseteq\HeurBPP$ implies $(\NP,\PSamp)\subseteq\HeurBPP$; their reduction is uniform, so it also gives the nonuniform analogue.

\paragraph{Hashing.} For a set $S$ of size $c$ and a uniformly random $h$ from a pairwise-independent family of maps into $\bits^k$, let $Z=|S\cap h^{-1}(0^k)|$ and $\mu=c2^{-k}$. Then $\E Z=\mu$ and $\mathrm{Var}(Z)\le\mu$.
\begin{lemma}\label{lem:hash}
(i) If $\mu\in[1/4,1/2]$, then $\Pr[Z=1]\ge\mu-\mu^2\ge 3/16$. (ii) Always $\Pr[Z=1]\le\mu$, and if $\mu\ge2$ then $\Pr[Z=1]\le 4/\mu$.
\end{lemma}
\begin{proof}
(i) Use $\one[Z=1]\ge Z-Z(Z-1)$ and $\E[Z(Z-1)]\le\mu^2$. (ii) $\Pr[Z=1]\le\E Z$. For $\mu\ge2$, Chebyshev gives $\Pr[Z=1]\le\Pr[|Z-\mu|\ge\mu-1]\le\mu/(\mu-1)^2\le 4/\mu$.
\end{proof}

\paragraph{Lengths and padding.} Several constructions below produce instances only at the lengths in an infinite set, for example at the multiples of three. Their bounds are stated at those lengths. Where a bound is claimed at all large lengths, the construction is extended to the remaining lengths by padding, and the bound is carried over by Lemma~\ref{lem:pad}. For a circuit $H$ on $n$ variables and $r\ge0$ write
\[
H^{+r}(x,y)=H(x)\wedge[y=0^r],\qquad x\in\bits^n,\ y\in\bits^r,
\]
for its padding to $n+r$ variables. For an ensemble $D$, let $D^{+r}$ draw $H\sim D_n$ and output $H^{+r}$, together with the witness $(w,0^r)$ if $D$ is solved and outputs the witness $w$.
\begin{lemma}[padding]\label{lem:pad}
\textup{(i)} $\Sol(H^{+r})=\Sol(H)\times\{0^r\}$. So $H^{+r}$ has as many solutions as $H$, its solution set is affine if and only if that of $H$ is, and $(w,0^r)$ is a witness of $H^{+r}$ if and only if $w$ is a witness of $H$.

\textup{(ii)} Fix $n$ and $r$. For every isolator $I'$ for circuits on $n+r$ variables there is an isolator $I$ for circuits on $n$ variables such that $\succI_I(D,n)=\succI_{I'}(D^{+r},n+r)$ for every ensemble $D$. Now let $r=r(n)$ depend on $n$, and apply this at every $n$. If $I'$ is a polynomial-size family and $r(n)$ is polynomially bounded, then $I$ is a polynomial-size family. If $I'$ is a probabilistic polynomial-time algorithm and $r(n)$ is computable in time polynomial in $n$, then so is $I$.

\textup{(iii)} Let $N\mapsto n(N)\le N$ be computable in polynomial time with $N\le\poly(n(N))$, and let $D^{\rm pad}$ be the ensemble that, at length $N$, draws from $D^{+r}$ with $n=n(N)$ and $r=N-n(N)$. If $D$ is samplable, or solved, then so is $D^{\rm pad}$. If every polynomial-size isolator $I$ satisfies $\succI_I(D,n)\le\beta(n)$ at all large $n$ in the range of $n(\cdot)$, then every polynomial-size isolator $I'$ satisfies $\succI_{I'}(D^{\rm pad},N)\le\beta(n(N))$ at all large $N$.
\end{lemma}
\begin{proof}
(i) is immediate from the definition. (ii) Let $I(H;\rho)$ be the circuit $x\mapsto I'(H^{+r};\rho)(x,0^r)$. Since $\Sol(I'(H^{+r};\rho))\subseteq\Sol(H^{+r})=\Sol(H)\times\{0^r\}$, we have $\Sol(I(H;\rho))\subseteq\Sol(H)$, and $x\mapsto(x,0^r)$ is a bijection from $\Sol(I(H;\rho))$ onto $\Sol(I'(H^{+r};\rho))$. So $I$ is an isolator, and on every $H$ and every $\rho$ it succeeds exactly when $I'$ succeeds on $H^{+r}$. (iii) The sampler of $D^{\rm pad}$ computes $n(N)$, runs the sampler of $D$ and pads. Suppose that $\succI_{I'}(D^{\rm pad},N)>\beta(n(N))$ for infinitely many $N$. Since $N\le\poly(n(N))$, these $N$ have infinitely many values of $n(N)$. For each such value $n$ fix one of these $N$ with $n(N)=n$, and let $I$ be, at length $n$, the isolator of (ii) for $r=N-n$. This is a polynomial-size family with $\succI_I(D,n)>\beta(n)$ at infinitely many $n$ in the range of $n(\cdot)$.
\end{proof}
Part (iii) is nonuniform, because the family $I$ hardwires one value of $r$ for each $n$. For probabilistic polynomial-time isolators we use (ii) directly, in a situation where $r$ takes only three values.

\section{Easy directions and a floor}\label{sec:easy}
\begin{proposition}[Conjecture~A, easy direction]\label{prop:A-easy}
Let $\mathcal C$ be the class of probabilistic polynomial-time algorithms or the class of polynomial-size circuit families. If no io-OWF for $\mathcal C$ exists, then every solved samplable ensemble has, for every polynomial $q$, an isolator in $\mathcal C$ with success at least $1-1/q(n)$ at all large $n$. For probabilistic polynomial-time algorithms this says that $\SAvgIso(1-1/q)$ holds for every polynomial $q$, and for circuit families that $\SAvgIso/\poly(1-1/q)$ does. If no OWF for $\mathcal C$ exists, then every solved samplable ensemble has, for every polynomial $q$, an isolator in $\mathcal C$ with success at least $1-1/q(n)$ at infinitely many $n$.
\end{proposition}
\begin{proof}
Let the sampler use $m(n)$ coins at length $n$. Adding unused coins, we may assume that $m$ is strictly increasing and $m(n)\ge n$. Write the sampler as $r\mapsto(H_r,w_r)$ for $r\in\bits^{m(n)}$. Define a map $g$ at every input length: on an input of length $m$ with $m(n)\le m<m(n+1)$ it outputs $H_r$, where $r$ consists of the first $m(n)$ input bits, and on inputs shorter than $m(1)$ it is the identity. So $g$ is computable in polynomial time, and for every such $m$ its output on a uniform input of length $m$ is distributed as $D_n$. An inverter for $g$ receives the input length $m$ in unary together with the image. Let $q$ be a polynomial, which we may assume to be nondecreasing.

If no io-OWF for $\mathcal C$ exists, then $g$ is not a weak io-OWF for $\mathcal C$, by the amplification recalled in Section~\ref{sec:prelim}. So there is an inverter $A$ in $\mathcal C$ that, at all large input lengths $m$, returns a preimage of $g(z)$ for uniform $z\in\bits^m$ with probability at least $1-1/q(m)$. On input $H$ on $n$ variables, the isolator runs $A$ at the input length $m(n)$, obtains $r'$, computes $w_{r'}$, and outputs $H\wedge[x=w_{r'}]$ if $H(w_{r'})=1$, and $H$ otherwise. Whenever $g(r')=H$ the sampler's correctness gives $w_{r'}\in\Sol(H)$, and then the output has exactly one solution. This happens with probability at least $1-1/q(m(n))\ge1-1/q(n)$ at all large $n$. The isolator belongs to $\mathcal C$ because $A$ does.

If no OWF for $\mathcal C$ exists, then $g$ is not a weak OWF for $\mathcal C$, so there is an inverter $A$ in $\mathcal C$ that succeeds with probability at least $1-1/q(m)$ at infinitely many input lengths $m$. Each of these lengths lies in one interval $[m(n),m(n+1))$, and each interval contains only polynomially many lengths, so infinitely many $n$ have such a length in their interval. At length $n$ the isolator runs $A$ on $H$ at every input length $m$ in the interval of $n$, cuts each answer to its first $m(n)$ bits $r'$, and uses the first one with $H(w_{r'})=1$. At a good length $m$ this succeeds with probability at least $1-1/q(m)\ge1-1/q(n)$, because $H\sim D_n$ has the distribution of $g$ on a uniform input of length $m$.
\end{proof}

\begin{proposition}[Conjecture~B, easy direction]\label{prop:B-easy}
If $(\NP,\PSamp)\subseteq\HeurBPP$, then $\AvgIso(1-1/q)$ holds for every polynomial $q$.
\end{proposition}
\begin{proof}
Fix a samplable ensemble $D$ and $q$. Let $L$ be the $\NP$ language of tuples $(H,k,h,j)$ for which some $x$ has $H(x)=1$, $h(x)=0^k$ and $x_j=1$; here $h$ is from a pairwise-independent family of maps $\bits^n\to\bits^k$. Let $D'$ draw $H\sim D_n$ and, uniformly and independently, $k\in\{1,\dots,n+2\}$, $h$ and $j\in[n]$. Then $D'$ is samplable. Let $B$ be a heuristic algorithm for $(L,D')$ with error $\delta=1/(64q\,n(n+2))$, amplified by majority so that it answers each instance on which it is not in error correctly with probability $1-2^{-2n}$.

For $H\sim D_n$ let $k^\ast=\lfloor\log_2|\Sol(H)|\rfloor+2\in\{2,\dots,n+2\}$. Call $(H,h)$ \emph{bad} if $B$ errs on $(H,k^\ast,h,j)$ for some $j$. Since $k=k^\ast$ has probability $1/(n+2)$ under $D'$, a union bound over $j$ gives $\Pr_{H,h}[(H,h)\text{ bad}]\le n(n+2)\delta=1/(64q)$. By Markov's inequality, for all but a $1/(4q)$ fraction of $H$, at most a $1/16$ fraction of the $h$ are bad.

The isolator repeats $t=16\lceil\ln(4q)\rceil$ rounds. Each round draws $h$, and for every $k$ reads $x_j=B(H,k,h,j)$ for $j=1,\dots,n$; it keeps the first $x$ with $H(x)=1$. It outputs $H\wedge[x=x^\ast]$ for the first kept $x^\ast$, and $H$ if no round keeps one. If $h$ isolates at $k^\ast$ and $(H,h)$ is not bad, the round recovers the unique surviving witness. By Lemma~\ref{lem:hash}(i), $h$ isolates with probability at least $3/16$. So for a good $H$ each round succeeds with probability at least $1/8$, and the failure probability is at most $1/(4q)+(7/8)^t+n2^{-n}<1/q$.
\end{proof}

\begin{proposition}[floor for polynomially many solutions]\label{prop:floor}
If $|\Sol(H)|<2^{L+1}$ for every $H$ in the support of $D_n$, then the isolator $H\mapsto H\wedge[h(x)=0^k]$, with $k$ uniform in $\{2,\dots,L+2\}$, succeeds with probability at least $3/(16(L+1))$ on every such $H$. In particular, if $|\Sol(H)|\le n^c$, then $L=\lfloor c\log_2n\rfloor$ gives success at least $3/(16(c\log_2n+1))$.
\end{proposition}
\begin{proof}
For $s=|\Sol(H)|$ we have $\lfloor\log_2s\rfloor\le L$, so the value $k=\lfloor\log_2 s\rfloor+2$ lies in the range, and it gives $s2^{-k}\in[1/4,1/2)$; apply Lemma~\ref{lem:hash}(i). If $s\le n^c$, then $\lfloor\log_2s\rfloor\le\lfloor c\log_2n\rfloor$.
\end{proof}

\section{Planted lists from injective one-way functions}\label{sec:planted}
\begin{theorem}\label{thm:main}
Let $f$ be a one-way function, secure against polynomial-size circuits, such that $\Pr_r[|f^{-1}(f(r))|>1]$ is negligible (for example, an injective OWF). For every constant $c\ge1$ there is a solved samplable ensemble $D^{(c)}$, with $|\Sol(H)|\le n^c$ except with negligible probability, and for every instance if $f$ is injective, such that every polynomial-size isolator $I$ satisfies, for all large $n$,
\[
\succI_I(D^{(c)},n)\le\frac{4}{c\log_2 n}+\negl(n).
\]
\end{theorem}

\paragraph{The ensemble.} Let $L=\lfloor c\log_2n\rfloor$ and $M=2^L\le n^c$, so that $L+1\ge c\log_2n$. The sampler:
\begin{enumerate}
\item picks $k\in\{0,\dots,L\}$ and $i_0\in[M]$ uniformly, and sets $T=\{i_0\}\cup\{i\ne i_0:\xi_i=1\}$ for independent coins $\xi_i$ of bias $\pi=2^{-k}$;
\item for each $i\in[M]$ picks $r_i,s_i\in\bits^n$ uniformly, and sets $y_i=f(r_i)$ and $\beta_i=\langle r_i,s_i\rangle\oplus\one[i\notin T]$;
\item outputs $H(x)=\bigvee_{i\in[M]}\bigl[f(x)=y_i\wedge\langle x,s_i\rangle=\beta_i\bigr]$ and the witness $r_{i_0}$.
\end{enumerate}
Call an entry \emph{real} if its bit is correct and \emph{fake} otherwise. Except with negligible probability, every $r_i$ has a singleton fibre and the $r_i$ are distinct. Then entry $i$ is satisfied exactly by $r_i$ when $i\in T$, and by nothing when $i\notin T$, so $\Sol(H)=\{r_i:i\in T\}$. For every choice of the coins the witness $r_{i_0}$ satisfies entry $i_0$, because $i_0\in T$, so the ensemble is solved. If $f$ is injective, then for every choice of the coins entry $i$ can only be satisfied by $r_i$, and it is iff $i\in T$; so $\Sol(H)=\{r_i:i\in T\}$ and $|\Sol(H)|\le M\le n^c$ for every instance.

\begin{lemma}[counting lemma]\label{lem:count}
For every fixed $A\subseteq[M]$, $\Pr_{k,i_0,\xi}\bigl[|T\cap A|=1\bigr]\le4/(L+1)$.
\end{lemma}
\begin{proof}
Let $a=|A|\ge1$ and $\pi=2^{-k}$. Conditioned on $k$, the event needs either $i_0\in A$ and no other element of $A$ selected, or $i_0\notin A$ and exactly one element of $A$ selected. Its probability is at most $(a/M+a\pi)(1-\pi)^{a-1}\le 2a\pi(1-\pi)^{a-1}$, since $\pi\ge2^{-L}=1/M$. It remains to show $\sum_{k\ge0}a2^{-k}(1-2^{-k})^{a-1}\le2$. Give each of $a$ items an independent level $G_j$ with $\Pr[G_j\ge k]=2^{-k}$, and say that item $j$ is selected at level $k$ if $G_j\ge k$. Then $a2^{-k}(1-2^{-k})^{a-1}$ is the probability that exactly one item is selected at level $k$, and the sum is the expected number of such levels. Those levels exist only if the largest level $G_{(1)}$ is attained by a single item, and they are then the levels $k$ with $G_{(2)}<k\le G_{(1)}$, where $G_{(2)}=-1$ if $a=1$. Conditioned on $G_{(2)}=m$ and on the identity of the top item, memorylessness makes $G_{(1)}-m$ geometric on $\{1,2,\dots\}$ with mean $2$. So the expected number of levels is at most $2$, and dividing by $L+1$ gives the claim.
\end{proof}
\noindent The bound $2$ is attained at $a=1$, and the sum tends to $1/\ln2\approx1.44$ for large $a$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $I$, write $P=I(H;\rho)$, and define the test
\[
Z=\one\bigl[\,|\{i\in T:P(r_i)=1\}|=1\,\bigr],
\]
which is computable from $T$, $(r_i)_{i\in T}$ and $P$. In the real experiment, $Z$ coincides with success except on the negligible event above.

Let $E'$ be the experiment in which every entry is real, while $k$, $i_0$ and $T$ are drawn as before but not used to build $H$. In $E'$, $T$ is independent of $(H,\rho,(r_i)_i)$, so $A=\{i:P(r_i)=1\}$ is independent of $T$, and Lemma~\ref{lem:count} gives $\E_{E'}[Z]\le4/(L+1)\le4/(c\log_2n)$.

The two experiments differ only in the entries outside $T$. For $h\in\{0,\dots,M\}$ let hybrid $h$ make every position $i\le h$ real, and a position $i>h$ real iff $i\in T$. Hybrid $0$ is the real experiment and hybrid $M$ is $E'$. Hybrids $h-1$ and $h$ differ only at position $h$, and only when $h\notin T$. They are distinguished by a circuit that samples $k,i_0,T$ and all entries except position $h$ itself (it knows every $r_i$ it sampled), embeds a challenge $(f(r),s,b)$ at position $h$ if $h\notin T$, and a real entry of its own otherwise, runs $I$ and outputs $Z$. The test never needs the challenge's preimage, because it is used only when $h\notin T$. By Goldreich--Levin each advantage is negligible, so $|\E_{\rm real}[Z]-\E_{E'}[Z]|\le M\cdot\negl(n)$.
\end{proof}

\begin{corollary}[Conjecture~A for $a\le1$]\label{cor:A}
If injective OWFs exist, then for every $a\le1$ there is a solved samplable ensemble on which no polynomial-size isolator has success $1/(\log n)^a$ at all large $n$. So $\SAvgIso/\poly(1/(\log n)^a)$ fails, and with it $\SAvgIso(1/(\log n)^a)$. For $a=1$ take $c>4$; every polynomial-size isolator then falls below the threshold at all large $n$. In the other direction, by Proposition~\ref{prop:A-easy}, if $\SAvgIso/\poly(1-1/q)$ fails for some $q$, then an io-OWF exists, and if $\SAvgIso(1-1/q)$ fails for some $q$, then an io-OWF secure against probabilistic polynomial-time algorithms exists. So the threshold version of Conjecture~A holds for all $a\le1$ with circuit families as adversaries and as isolators, up to the gap between injective OWFs and io-OWFs. For uniform isolators, the one-way function obtained in the second direction is secure against uniform algorithms only.
\end{corollary}

\begin{remark}[why injectivity]\label{rem:injective}
Injectivity is used only to make $\Sol(H)$ equal to the planted set, so that success is the efficient test $Z$. For a PRG $G$, fake entries $u\in\bits^{2n}$ are automatically empty, but a real entry $G(r)$ contributes its whole fibre, which is neither planted nor enumerable. Pinning $r$ with a hash fails, since for linear $h$ the value $h(r)$ reveals $r$. Isolating fibres first with the hypothesis, and then planting, conditions on an event of probability about $1/|G^{-1}(G(r))|$, which destroys pseudorandomness. One-way permutations are black-box separated from OWFs~\cite{KSS00,Rudich88}, and we know of no construction of (almost-)injective OWFs from OWFs. We therefore expect that removing injectivity without obfuscation requires a different kind of ensemble.
\end{remark}

\section{Obfuscated random flats}\label{sec:io}
This section makes the obfuscation barrier of~\cite{BDobf} average-case. To keep it self-contained we first restate, with proofs, the four tools that we take from~\cite{BDobf}: the form of the obfuscation assumption, the balanced gadget, the law of its random affine image, and the flag bound. The flag bound is used again in Section~\ref{sec:bb}.

\paragraph{Obfuscation.} An \emph{obfuscator} $\Obf$ is a probabilistic polynomial-time algorithm that maps $(1^\lambda,J)$ to a circuit on the variables of $J$. It is \emph{perfectly correct} if, for every circuit $J$ with at most $\lambda$ gates and variables and for every choice of its coins, $\Obf(1^\lambda,J)$ computes the same function as $J$. This is the functionality requirement of the standard definitions~\cite{BGI01,GGHRSW13}, and we assume it: in this paper obfuscators are perfectly correct, except in Remark~\ref{rem:corr}, which treats obfuscators that are correct only up to a negligible error probability. A perfectly correct obfuscator is an \emph{indistinguishability obfuscator} (iO) \emph{secure against size $T$} if there is a negligible $e_{\rm iO}(\lambda)$ such that, for every two circuits $J_0,J_1$ with the same variables and the same number of gates, at most $\lambda$, that compute the same function, for every auxiliary string $z$, and for every circuit $A$ of size at most $T(\lambda)$,
\[
\bigl|\Pr[A(z,\Obf(1^\lambda,J_0))=1]-\Pr[A(z,\Obf(1^\lambda,J_1))=1]\bigr|\le e_{\rm iO}(\lambda).
\]
For polynomial $T$ this is the usual nonuniform definition~\cite{BGI01,JLS21}. That definition quantifies over families of samplers of triples $(J_0,J_1,z)$ and distinguishers. If its bound failed for fixed triples at infinitely many $\lambda$, a nonuniform sampler would hardwire one maximizing triple at each such $\lambda$, and a nonuniform distinguisher the corresponding test. So one negligible bound holds for all fixed triples at once, and no union bound over triples is involved. Before obfuscation all circuits below are padded to a common number of gates $s(v)\ge3v$, the \emph{padding size}, which is a polynomial, and the security parameter is $\lambda=s(v)$. We write $\mathrm{Pad}$ for this padding, which adds gates and no variables and does not change the function that a circuit computes. When a size bound is given as a function $T(v)$ of $v$, we say that $\Obf$ is secure against circuits of size $T(v)$ \emph{at security parameter $s(v)$} if the displayed inequality holds with $\lambda=s(v)$ for all circuits $A$ of size at most $T(v)$, with an error $e_{\rm iO}$ that is negligible in $v$. The ensembles of this section depend on $s$, which we suppress in the notation. Theorem~\ref{thm:io} needs $s$ to be at least the size of the gadgets that its proof builds from the generator, and every larger polynomial serves as well. A PRG is secure against size $T$ if every circuit of size $T$ distinguishes its output from uniform with negligible advantage.

\paragraph{The balanced gadget.} Let $C$ be a \emph{source} circuit on $v$ variables. Identify $\bits^v$ with the field $\F=\F_{2^v}$ through a fixed irreducible polynomial of degree $v$, whose coefficients are hardwired in the reduction, or computed by it when the reduction is uniform (see the proof of Theorem~\ref{thm:io}); the sampler of the hard ensemble does not need it. Field operations and inversion have polynomial-size circuits. Let $U_m\le\F_2^v$ be spanned by the first $m$ coordinate directions and let $V_{v-m}\le\F$ be spanned by the first $v-m$ coordinates. For $0\le m\le v$ the \emph{balanced gadget} on three blocks of $v$ variables is
\[
G_{C,m}(u,\alpha,z)=[u\in U_m]\wedge[\alpha\in V_{v-m}]\wedge F_C(\alpha,z),\qquad F_C(\alpha,z)=\begin{cases}[z=0]&\alpha=0,\\ C(\alpha^{-1}z)&\alpha\ne0.\end{cases}
\]
\begin{lemma}[exact affine realization]\label{lem:balanced}
If $C$ is unsatisfiable, then $\Sol(G_{C,m})=K^0_m:=U_m\times\{0\}\times\{0\}$, of dimension $m$. If $C$ has exactly one solution $w$, then
\[
\Sol(G_{C,m})=W_{m,w}:=U_m\times\{(\alpha,\alpha w):\alpha\in V_{v-m}\},
\]
a linear space of dimension $v$ that contains $K^0_m$. The size of $G_{C,m}$ is polynomial in $v$ and the size of $C$.
\end{lemma}
\begin{proof}
If $C$ has no solution, the branch $\alpha\ne0$ is never satisfied, which leaves $(\alpha,z)=(0,0)$. If $w$ is the unique solution, each $\alpha\ne0$ forces $z=\alpha w$, and $\alpha=0$ forces $z=0$. Multiplication by $w$ is $\F_2$-linear, and the graph $\{(\alpha,\alpha w)\}$ over $V_{v-m}$ has dimension $v-m$, also when $w=0$. The block $u$ adds $m$ independent directions.
\end{proof}
For an affine bijection $g$ of $\F_2^{3v}$ let
\[
J_{C,m,g}=G_{C,m}\circ g^{-1},\qquad K=g(K^0_m),
\]
so that $\Sol(J_{C,m,g})=g(\Sol(G_{C,m}))$. An origin and a basis of the directions of $K$ are computed from $g$, and $K$ can be enumerated in time $2^m\poly(v)$.
\begin{lemma}[uniform nested flats]\label{lem:orbit}
Let $g$ be a uniform affine bijection of $\F_2^{3v}$. For every $m$, $K=g(K^0_m)$ is a uniform affine $m$-flat. If $C$ has the unique solution $w$, then $S=g(W_{m,w})$ is a uniform affine $v$-flat, its law does not depend on $m$, and conditionally on $(S,m)$ the flat $K$ is uniform among the affine $m$-flats inside $S$.
\end{lemma}
\begin{proof}
The affine group acts transitively on the pairs $(K,S)$ of nested flats of dimensions $m\le v$: choose an origin in $K$, extend a basis of its directions to one of $S$ and then to one of the whole space, and map one such choice to another. So the image of a fixed pair under a uniform $g$ is a uniform pair, because all stabilizers have the same size. Every $v$-flat contains the same number of $m$-flats, which gives the marginal and the conditional law.
\end{proof}
A uniform $m\in\{0,\dots,d\}$ and a uniform $g$ are sampled with fair coins by rejection: draw up to $16(v+1)$ uniform matrices and take the first invertible one, and likewise for $m$ in a range of size a power of two; if every trial fails, take the identity matrix, respectively $m=0$. Each trial succeeds with probability at least $1/4$, so the output is within total variation distance $\eta_v\le2^{-v}$ of the ideal pair. For every choice of the coins it is a valid pair: $0\le m\le d$ and $g$ is an affine bijection. We call this the \emph{standard sampler} of $(m,g)$.

\begin{lemma}[flag bound]\label{lem:flag}
Let $S$ be an affine space over $\F_2$ of dimension $v$, let $0\le d\le v$, and for $0\le m\le d$ let $K_m$ be a uniform affine $m$-flat inside $S$. For every fixed set $R\subseteq S$,
\[
\sum_{m=0}^d\Pr\bigl[|R\cap K_m|=1\bigr]\le2-2^{-d}.
\]
\end{lemma}
\begin{proof}
Only the marginal laws of the $K_m$ matter, so we may couple them in a descending chain: $K_d$ is a uniform $d$-flat, and $K_{m-1}$ is a uniform affine hyperplane of $K_m$. By symmetry each $K_m$ is a uniform $m$-flat. Let $j$ be the largest $m$ with $|R\cap K_m|=1$, if there is one, and let $x$ be the point of $R\cap K_j$. For $m<j$ we have $R\cap K_m\subseteq\{x\}$, so the intersection is a singleton iff $x\in K_m$. A uniform hyperplane of a flat contains a given point of the flat with probability $1/2$, and each step is drawn freshly given the current flat. So, given the chain down to $K_j$, the expected number of $m\le j$ with a singleton intersection is $1+1/2+\dots+2^{-j}\le2-2^{-d}$. By the choice of $j$ no larger $m$ contributes.
\end{proof}
The bound holds for arbitrary sets $R$, not only for affine ones.

\begin{definition}[obfuscated random flats]\label{def:flats}
For $0\le d\le v$, the ensemble $\mathcal E_d$ on $n=3v$ variables draws $(m,g)$ with the standard sampler, puts $K=g(K^0_m)$, and outputs $H=\Obf(1^\lambda,\mathrm{Pad}(J_K))$, where $J_K$ is the canonical membership circuit of $K$, given by its reduced linear equations in a fixed layout. The sampler outputs the origin $o=g(0)$ of $K$ as witness and also knows a basis of $K$.
\end{definition}
Up to the distance $\eta_v$, $K$ is a uniform affine flat of uniform dimension $m\le d$.

\begin{proposition}[the ensemble is solved and affine; a generic isolator]\label{prop:flats-floor}
\textup{(i)} For every choice of the coins of the sampler and of the obfuscator, the instance $H$ of $\mathcal E_d$ satisfies $\Sol(H)=K$. So $\Sol(H)$ is an affine flat of dimension $m\le d$, and the witness $o$ lies in it. Hence $\mathcal E_d$ is a solved samplable ensemble all of whose solution sets are affine.

\textup{(ii)} The isolator that guesses $m'\in\{0,\dots,d\}$ uniformly and adds $m'$ uniformly random affine equations succeeds on $\mathcal E_d$ with probability at least $\frac1{d+1}\prod_{i\ge1}(1-2^{-i})>0.28/(d+1)$.
\end{proposition}
\begin{proof}
(i) The standard sampler always returns a dimension $0\le m\le d$ and an affine bijection $g$. So $K=g(K^0_m)$ is an affine $m$-flat, and it contains $o=g(0)$ because $0\in K^0_m$. The circuit $J_K$ accepts exactly the points of $K$. Padding does not change this function, and by perfect correctness neither does the obfuscator, whatever its coins. So $H(x)=1$ iff $x\in K$. The sampler runs in polynomial time.

(ii) The guess $m'$ is uniform and independent of the instance, so $m'=m$ with probability $1/(d+1)$. In that case the restriction of the random linear part to the direction space of $K$ is a uniform $m\times m$ matrix, which is invertible with probability $\prod_{i=1}^m(1-2^{-i})$; then exactly one point of $K=\Sol(H)$ survives.
\end{proof}

\begin{theorem}\label{thm:io}
Let $G:\bits^v\to\bits^{2v}$ be a PRG and $\Obf$ an iO, and let $d=d(v)$ with $16\le d(v)\le v$. Suppose that, for every polynomial $q$, both are secure against circuits of size $2^{d(v)}q(v)$, the obfuscator at security parameter $s(v)$, and let the padding size $s$ of $\mathcal E_d$ be at least the size of the gadgets in the proof below, which is a polynomial determined by $G$. Then every polynomial-size isolator satisfies $\succI_I(\mathcal E_d,3v)<8/d$ for all large $v$.

The proof gives the following reduction, which Section~\ref{sec:C} uses again. Let $G$ be any polynomial-time map from $v$ bits to $2v$ bits, and let $\Obf$ and the padding size be as above. For every polynomial-size isolator $I$ there is a randomized circuit family $\mathcal D$ of size $2^{d(v)}\poly(v)$ such that, at every large $v$ with $\succI_I(\mathcal E_d,3v)\ge8/d$,
\[
\Pr[\mathcal D(U_{2v})=1]-\Pr[\mathcal D(G(U_v))=1]\ \ge\ 1-o(1).
\]
If $I$ is a probabilistic polynomial-time algorithm and $d(v)$ is computable in time $\poly(v)$, then $\mathcal D$ is a probabilistic algorithm with running time $2^d\poly(v)$.
\end{theorem}
\begin{proof}
Fix $I$ and write $p=\succI_I(\mathcal E_d,3v)$. We build a distinguisher $\mathcal D$ for $G$ of size $2^d\poly(v)$ and show that its advantage is $1-o(1)$ at every large $v$ with $p\ge8/d$. This is the reduction in the statement. The first claim follows from it: if $p\ge8/d$ held at infinitely many $v$, then $\mathcal D$ would contradict the security of $G$ at those $v$.

\emph{Sources.} For $y\in\bits^{2v}$, an affine map $h:\bits^v\to\bits^{v+1}$ and $r\in[v+1]$, put $C_{y,h,r}(x)=[G(x)=y]\wedge[h(x)_{1..r}=0^r]$. All gadgets $J_{C,m,g}$ of these sources, and all membership circuits used below, are padded to the padding size $s(v)$.

\emph{The test.} For a challenge circuit $\tilde J$ and a basis of an affine $m$-flat $K$ with $m\le d$, the test runs $D=I(\tilde J)$ with fresh coins, evaluates $D$ on the $2^m$ points of $K$, and accepts iff $|\Sol(D)\cap K|=1$. It is a circuit of size $2^d\poly(v)$ that receives the basis as auxiliary input; neither the obfuscator nor the isolator sees the basis. For a source $C$ let $a(C)$ be the probability that the test accepts $\tilde J=\Obf(\mathrm{Pad}(J_{C,m,g}))$ and $K=g(K^0_m)$, when $(m,g)$ comes from the standard sampler.

\emph{Unsatisfiable sources.} Let $C$ be unsatisfiable. By Lemma~\ref{lem:balanced}, for every $(m,g)$ the circuits $J_{C,m,g}$ and $J_K$ compute the same function. Replace the obfuscation of the first by an obfuscation of the second. For each fixed $(m,g)$ this changes the acceptance probability of the test by at most $e_{\rm iO}$, and so it does on average. After the replacement the experiment is exactly that of $\mathcal E_d$. There the test accepts whenever isolation succeeds, because $\Sol(D)\subseteq\Sol(H)=K$ by Proposition~\ref{prop:flats-floor}(i). Hence
\[
a(C)\ge p-e_{\rm iO}.
\]

\emph{Uniquely satisfiable sources.} Let $C$ have exactly one solution $w$, and consider first an ideal uniform pair $(m,g)$. Let $S=g(W_{m,w})$, and let $J^\star_S$ be the canonical membership circuit of $S$, which is determined by $S$ alone. It is needed only in the analysis. By Lemma~\ref{lem:balanced}, $J_{C,m,g}$ and $J^\star_S$ compute the same function, so replacing the obfuscation of the first by a fresh obfuscation of the second changes the acceptance probability by at most $e_{\rm iO}$, for each fixed $(m,g)$ and on average. In the new experiment the output $D^\star$ of the isolator depends on $S$ and on fresh coins only. So, conditionally on $S$, it is independent of $(m,K)$, and by Lemma~\ref{lem:orbit} the dimension $m$ is uniform in $\{0,\dots,d\}$ and $K$ is a uniform $m$-flat inside $S$. Lemma~\ref{lem:flag} with the fixed set $R=\Sol(D^\star)\cap S$ bounds the acceptance probability by $2/(d+1)$. This step uses no property of $D^\star$ other than its independence of $(m,K)$, since the test only looks at $\Sol(D^\star)\cap K$ and $K\subseteq S$. Returning to the standard sampler costs $\eta_v$, so
\[
a(C)\le\frac2{d+1}+e_{\rm iO}+\eta_v .
\]
The security bound is applied to fixed pairs of circuits with a fixed auxiliary string, and then averaged; no factor for the number of pairs appears. The error terms $e_{\rm iO}$ and $\eta_v$ are negligible in $v$, hence below $1/(8(d+1))$ for large $v$. So uniquely satisfiable sources have $a\le3/(d+1)$ at every large $v$, and unsatisfiable sources have $a\ge 7/(d+1)$ at every large $v$ with $p\ge8/d$.

\emph{Distinguisher.} On input $y$, draw $t=16\lceil\log_2v\rceil$ maps $h$ for each $r\in[v+1]$. Estimate $a(C_{y,h,r})$ for every resulting source from $O((d+1)^2\log v)$ independent trials. Output $0$ (``pseudorandom'') if some estimate falls below $5/(d+1)$, and $1$ (``random'') otherwise. The size is $2^d\poly(v)$.

If $y$ is uniform, then $y\notin G(\bits^v)$ except with probability $2^{-v}$, so every source is unsatisfiable. If $p\ge8/d$, then by Hoeffding's inequality and a union bound over the $t(v+1)$ sources, the output is ``random'' with probability $1-o(1)$. If $y=G(x_0)$, let $F=|G^{-1}(y)|$ and $r^\ast=\lceil\log_2F\rceil+1$, so that $F2^{-r^\ast}\in(1/4,1/2]$. By Lemma~\ref{lem:hash}(i), each $h$ makes $C_{y,h,r^\ast}$ uniquely satisfiable with probability at least $3/16$, so with probability $1-(13/16)^t$ some source has $a\le3/(d+1)$, and the output is ``pseudorandom'' with probability $1-o(1)$, whatever the value of $p$. Sources with several witnesses can only add low estimates and never cause a false ``random''.

\emph{Uniformity.} Let $I$ be a probabilistic polynomial-time algorithm and let $d(v)$ be computable in time $\poly(v)$. Then every step of $\mathcal D$ is an algorithm: the standard sampler, the obfuscator, $I$ and the enumeration of $K$ are, and an irreducible polynomial of degree $v$ over $\F_2$ is computed in deterministic polynomial time~\cite{Shoup90}. The security of $\Obf$ enters only the analysis, where it is applied to the test with the source, the pair $(m,g)$ and the basis fixed.
\end{proof}

\paragraph{All lengths.} Definition~\ref{def:flats} produces circuits on $3v$ variables. For a length $n\ge3$ write $n=3v+r$ with $v=\lfloor n/3\rfloor$ and $r\in\{0,1,2\}$. For a function $d=d(n)$ with $0\le d(n)\le\lfloor n/3\rfloor$ that is computable in time polynomial in $n$, we also write $\mathcal E_d$ for the ensemble that, at length $n$, draws $H$ as in Definition~\ref{def:flats} on $3v$ variables with the dimension bound $d(n)$, and outputs the circuit $H^{+r}$ of Section~\ref{sec:prelim} with the witness $(o,0^r)$. So $r$ dummy variables are added and fixed to zero; this is not the padding $\mathrm{Pad}$ of gates. At $n=3v$ nothing changes. By Proposition~\ref{prop:flats-floor}(i) and Lemma~\ref{lem:pad}(i), for every choice of the coins the solution set is the affine flat $K\times\{0^r\}$, of dimension $m\le d(n)$, and the witness lies in it. So $\mathcal E_d$ is, at every length, a solved samplable ensemble all of whose solution sets are affine.

\begin{corollary}[Theorem~\ref{thm:io} at all lengths]\label{cor:io-all}
Let $d=d(n)$ be as above with $16\le d(n)\le\lfloor n/3\rfloor$ for all large $n$, and write $v=\lfloor n/3\rfloor$. Let $G:\bits^v\to\bits^{2v}$ be a PRG and $\Obf$ an iO, and suppose that, for every polynomial $q$, both are secure against circuits of size $2^{d(n)}q(n)$ for each of the three lengths $n\in\{3v,3v+1,3v+2\}$, the obfuscator at security parameter $s(v)$. Let the padding size $s$ be as in Theorem~\ref{thm:io}. Then every polynomial-size isolator satisfies
\[
\succI_I(\mathcal E_d,n)<\frac8{d(n)}\qquad\text{for all large }n,
\]
and the generic isolator of Proposition~\ref{prop:flats-floor}(ii) succeeds on $\mathcal E_d$ with probability more than $0.28/(d(n)+1)$ at every $n\ge3$.
\end{corollary}
\begin{proof}
Suppose that $\succI_{I'}(\mathcal E_d,n)\ge8/d(n)$ for some polynomial-size $I'$ and infinitely many $n$. Some $r\in\{0,1,2\}$ occurs as $n\bmod3$ for infinitely many of them. Put $d_r(v)=d(3v+r)$. At the lengths $n=3v+r$ the ensemble $\mathcal E_d$ is $(\mathcal E_{d_r})^{+r}$, where $\mathcal E_{d_r}$ is the ensemble of Definition~\ref{def:flats} on $3v$ variables. Lemma~\ref{lem:pad}(ii) gives a polynomial-size isolator $I$ with $\succI_I(\mathcal E_{d_r},3v)=\succI_{I'}(\mathcal E_d,3v+r)\ge8/d_r(v)$ at infinitely many $v$. This contradicts Theorem~\ref{thm:io} for $d_r$, whose hypotheses hold by assumption. For the generic isolator, the proof of Proposition~\ref{prop:flats-floor}(ii) uses only that the solution set is an affine flat of dimension at most $d$: whatever the dimension $m$ is, the guess equals it with probability $1/(d+1)$. This applies to the flat $K\times\{0^r\}$.
\end{proof}

\begin{corollary}[Conjecture~A on affine ensembles]\label{cor:io}
Let $\Obf$ be an iO, and take $\mathcal E_d$ at all lengths, with $v=\lfloor n/3\rfloor$.
\begin{enumerate}
\item \emph{Polynomial security.} Suppose that $\Obf$ is secure against every polynomial size and that an OWF exists. Then for every constant $K\ge1$ and every sufficiently large polynomial padding size, the ensemble $\mathcal E_d$ with $d(n)=\lceil K\log_2n\rceil$ satisfies $\succI_I(\mathcal E_d,n)<8/(K\log_2n)$ for every polynomial-size isolator $I$ and all large $n$, while the generic isolator achieves $0.28/(d(n)+1)$. So its optimal isolation probability is $\Theta(1/(K\log n))$, and $\SAvgIso(1/(\log n)^a)$ fails on affine ensembles for every $a\le1$.
\item \emph{Quasi-polynomial security.} Let $a>1$, and suppose that $\Obf$, at security parameter $s(v)$, and a PRG $G:\bits^v\to\bits^{2v}$ are secure against circuits of size $2^{9(\log_2(3v+2))^a}$. Then the ensemble $\mathcal E_d$ with $d(n)=8\lceil(\log_2n)^a\rceil$ satisfies $\succI_I(\mathcal E_d,n)<1/(\log_2n)^a$ for every polynomial-size isolator $I$ and all large $n$. So under these assumptions $\SAvgIso(1/(\log n)^a)$ fails on affine ensembles for this $a$, which is the conclusion of the hard direction of Conjecture~A beyond $a=1$.
\item \emph{Exponential security.} Suppose that, for constants $\delta,\gamma\in(0,1]$, $\Obf$ is secure against circuits of size $2^{\lambda^\delta}$ and a PRG $G:\bits^v\to\bits^{2v}$ is secure against circuits of size $2^{\gamma v}$. Take a padding size $s(v)\ge v^{\lceil2/\delta\rceil}$ and $d(n)=\lfloor\gamma v/2\rfloor$. Then every polynomial-size isolator succeeds on $\mathcal E_d$ with probability less than $8/d(n)=O(1/n)$ at all large $n$, while the generic isolator achieves $0.28/(d(n)+1)=\Omega(1/n)$. So Valiant--Vazirani is optimal on average up to a constant factor, on one solved samplable ensemble with affine solution sets.
\end{enumerate}
\end{corollary}
\begin{proof}
All three items are instances of Corollary~\ref{cor:io-all}. Let $q$ be a polynomial.

(1) From the OWF, \cite{HILL99} builds generators $G_k$ with seed lengths $\ell(k)$, as recalled in Section~\ref{sec:prelim}. For each $v$ let $k$ be the largest index with $\ell(k)\le v$, and let $G:\bits^v\to\bits^{2v}$ apply $G_k$, stretched to $2v$ bits, to the first $\ell(k)$ bits of its input. Since $v<\ell(k+1)$ is polynomial in $k$, this $G$ is a PRG that is secure against every polynomial size. The padding size has to be at least the size of the gadgets that the proof of Theorem~\ref{thm:io} builds from $G$. For large $n$ we have $16\le d(n)\le v$ and $2^{d(n)}q(n)\le2n^Kq(n)$, which is a polynomial, and $8/d(n)\le8/(K\log_2n)$. For the last claim take $K>8$: then the bound is below $1/\log_2n$, hence below $1/(\log n)^a$ for every $a\le1$ and all large $n$.

(2) For large $n$ we have $16\le d(n)\le v$, and $2^{d(n)}q(n)\le2^{8(\log_2n)^a+8}q(n)\le2^{9(\log_2n)^a}\le2^{9(\log_2(3v+2))^a}$ because $a>1$. Finally $8/d(n)\le1/(\log_2n)^a$.

(3) For large $n$ we have $16\le d(n)\le v$ and $2^{d(n)}q(n)\le2^{\gamma v/2}q(n)\le2^{\gamma v}$. Also $2^{d(n)}q(n)\le2^{v}\le2^{s(v)^\delta}$, because $s(v)^\delta\ge v^2$. Finally $d(n)=\Theta(n)$.
\end{proof}

\begin{remark}
The hard ensemble does not mention the OWF or the generator, which enter only through the padding size: it is an obfuscated random flat of hidden dimension. Only unsatisfiable-source gadgets use the isolator's guarantee, and there the solution set is the planted flat. This is why success can be tested and why an average-case guarantee is enough. The worst-case argument of~\cite{BDobf} also uses the guarantee only on these gadgets, which is why it transfers. For $a>1$ the test enumerates superpolynomially many points, which matches Proposition~\ref{prop:floor}.
\end{remark}

\begin{remark}[obfuscators with a correctness error]\label{rem:corr}
Suppose that $\Obf$ is correct only up to a negligible error: for every $J$, the circuit $\Obf(1^\lambda,J)$ computes the same function as $J$ except with probability $\epsilon_{\rm corr}(\lambda)$ over the coins of $\Obf$. Then Proposition~\ref{prop:flats-floor}(i) can fail: on a set of coins of probability at most $\epsilon_{\rm corr}$ the instance of Definition~\ref{def:flats} may have a solution set that is not affine, or that misses the witness, or that is empty. Two statements remain.

First, let the sampler evaluate its obfuscated circuit at $o$, and output the clear circuit $\mathrm{Pad}(J_K)$ instead when the value is $0$. Call the new ensemble $\mathcal E'_d$. For every choice of the coins its instance accepts $o$, so $\mathcal E'_d$ is a solved samplable ensemble. When the obfuscation is correct the instance is the obfuscated circuit, and $\Sol(H)=K$. So the solution set is an affine flat of dimension at most $d$ except with probability $\epsilon_{\rm corr}$.

Second, the bounds of this section hold for $\mathcal E'_d$ up to $\epsilon_{\rm corr}$. In the proof of Theorem~\ref{thm:io}, the step for unsatisfiable sources ends in the experiment that obfuscates $\mathrm{Pad}(J_K)$. On the event that this obfuscation is correct, which has probability at least $1-\epsilon_{\rm corr}$, it is the instance of $\mathcal E'_d$ and the test accepts whenever isolation succeeds. So $a(C)\ge p-\epsilon_{\rm corr}-e_{\rm iO}$ with $p=\succI_I(\mathcal E'_d,3v)$. The step for uniquely satisfiable sources does not use correctness. The margin $1/(8(d+1))$ absorbs the new term, and the theorem holds as stated. Proposition~\ref{prop:flats-floor}(ii) holds with $\epsilon_{\rm corr}$ subtracted.

So with such an obfuscator Corollary~\ref{cor:io} and Theorem~\ref{thm:dichotomy} hold for $\mathcal E'_d$, with ``affine'' replaced by ``affine except with negligible probability'', in the sense of Proposition~\ref{prop:regular}. Bitansky and Vaikuntanathan~\cite{BV17} show how to remove a correctness error from an obfuscator under a derandomization assumption.
\end{remark}

\section{A distributional transfer}\label{sec:dtransfer}
The worst-case theorems~\cite{BDstoc,BDflag} run the pruner on products of blocks whose slots are drawn from two minimax distributions, $\mu_0$ on unsatisfiable and $\mu_1$ on uniquely satisfiable descriptions. Two features make that argument distributional. First, the guarantee is used on the stages of a hybrid, and a uniform mixture of the stages is a single ensemble. Second, the test applied at each stage only asks whether \emph{some} retained point lies in a given slot. It never checks uniqueness, so it is a nondeterministic test, and its coins can be public. What remains is that $\mu_0$ and $\mu_1$ must be samplable.

\begin{definition}[stage-mixed parents]\label{def:parent}
Let $\mu_0,\mu_1$ be samplable ensembles of circuits on $v$ variables. For $t\ge1$, the ensemble $\Pi_t=\Pi_t(\mu_0,\mu_1)$ on $N=t(v+1)$ variables draws a stage $J\in\{0,\dots,t\}$ uniformly. For $i\le J$ it draws both slots $E_{i,0},E_{i,1}$ independently from $\mu_1$. For $i>J$ it draws a fair bit $c_i$, puts a draw from $\mu_1$ in slot $c_i$ and a draw from $\mu_0$ in the other. It outputs
\[
H(b,x)=\bigwedge_{i=1}^t E_{i,b_i}(x_i),\qquad b\in\bits^t,\ x_i\in\bits^v,
\]
written in a fixed layout that shows only the slot descriptions. Write $H_j$ for the output conditioned on $J=j$.
\end{definition}
If $\mu_1$ is supported on satisfiable circuits, every $H$ is satisfiable. $\Pi_t$ is samplable, and it is solved if $\mu_1$ is solved. If $\mu_0$ and $\mu_1$ produce circuits with at most one solution, every $\Sol(H)$ is a product of tagged singletons and pairs, hence affine.

\begin{theorem}[distributional transfer]\label{thm:dtransfer}
Let $\mu_1$ be supported on satisfiable circuits, and let a draw from $\mu_0$ be satisfiable with probability at most $e$. Let $I$ be an isolator of size $s_I$ with success $\sigma=\succI_I(\Pi_t,N)$. Then there is a nondeterministic circuit $T$ of size $\poly(s_I,N)$ with
\[
\Pr_{E\sim\mu_0}[T(E)=1]-\Pr_{E\sim\mu_1}[T(E)=1]\ \ge\ \frac{(t+1)\sigma-2}{2t}-e .
\]
If $I$ is a probabilistic polynomial-time algorithm, then $T$ can be taken to be a uniform two-message public-coin protocol (Arthur sends random bits, Merlin answers), with the same bound on its acceptance probabilities.
\end{theorem}
\begin{proof}
Let $a_j=\Pr[|\Sol(I(H_j))|=1]$ and $q_j=\Pr[\Sol(I(H_j))\ne\emptyset]$, so that $\sigma=\frac1{t+1}\sum_{j=0}^ta_j$ and $a_0\le q_0$.

Fix $j<t$ and put $i=j+1$, $c=c_i$. For a draw of $H_j$, let $\mathrm{Hit}$ be the event that some point of $\Sol(I(H_j))$ has $b_i=c$. Except with probability $e$ the slot $E_{i,1-c}$ is unsatisfiable, and then every point of $\Sol(I(H_j))\subseteq\Sol(H_j)$ has $b_i=c$. So $\Pr[\mathrm{Hit}]\ge q_j-e$. Now replace $E_{i,1-c}$ by a fresh draw from $\mu_1$. Block $i$ then holds two independent draws from $\mu_1$, so the new circuit has the law of $H_{j+1}$, and $c$ is a fair bit independent of the circuit and of the isolator's coins. Given the output, a singleton output therefore has $b_i=c$ with probability exactly $1/2$, and any output hits with probability at most $1$. So after the replacement $\Pr[\mathrm{Hit}]\le q_{j+1}-a_{j+1}/2$.

Let $T_{j,\omega}(E)$ be the following test, where $\omega$ fixes $c$, all other slots and the coins of $I$: build the circuit with $E$ in slot $(i,1-c)$, run $I$, guess a point $z=(b,x)$, and accept iff $b_i=c$, $H(z)=1$ and $I(H)(z)=1$. It is a nondeterministic circuit of size $\poly(s_I,N)$, and the two probabilities of $\mathrm{Hit}$ above are $\E_\omega\Pr_{\mu_0}[T_{j,\omega}]$ and $\E_\omega\Pr_{\mu_1}[T_{j,\omega}]$. Writing $g_j=\E_\omega\bigl(\Pr_{\mu_0}[T_{j,\omega}]-\Pr_{\mu_1}[T_{j,\omega}]\bigr)$, we get
\[
a_{j+1}\le2\bigl(q_{j+1}-q_j+e+g_j\bigr).
\]
Summing over $j<t$ and adding $a_0\le q_0$,
\[
(t+1)\sigma=\sum_{j=0}^ta_j\le q_0+2(q_t-q_0)+2te+2\sum_{j<t}g_j\le2+2te+2\sum_{j<t}g_j .
\]
So the average of $g_j$ over $j<t$ is at least $((t+1)\sigma-2)/(2t)-e$. Some $(j,\omega)$ attains the average, which gives $T$. If $I$ is uniform, Arthur draws $j$ and $\omega$ himself, which is possible because $\mu_0$, $\mu_1$ and $I$ are samplable, and Merlin sends $z$. The acceptance probabilities are then exactly the averages.
\end{proof}

The test never decides whether the output has exactly one point, which is the step the research plan identified as the obstacle to a uniform transfer: it only needs a point in a prescribed slot. Note also that the hypothesis is used on one samplable ensemble, $\Pi_t$, rather than on each hybrid.

\paragraph{Generators secure against nondeterministic circuits.} Rudich~\cite{Rudich97} studies generators that are secure against nondeterministic distinguishers. Since a nondeterministic circuit can always accept the image of a generator, only one direction is meaningful: the distinguisher has to accept uniform strings more often than outputs of the generator. In Rudich's definition, a \emph{super-bit} is a generator $g:\bits^\ell\to\bits^{\ell+1}$, computable in $\mathsf P/\poly$, such that for some constant $b>0$ and all large $\ell$, every nondeterministic circuit $T$ of size at most $S$, for any $S<2^{\ell^{b}}$, has $\Pr[T(U_{\ell+1})=1]-\Pr[T(g(U_\ell))=1]<1/S$. His \emph{super-bit conjecture} states that a super-bit exists. So the conjecture allows the generator to be computed by a nonuniform family of circuits.

Our application needs a different assumption, because the samplers of our ensembles are uniform algorithms and have to evaluate the generator. We say that $G:\bits^\ell\to\bits^{2\ell}$ is a \emph{uniform super-generator} if it is computable in polynomial time by a uniform algorithm and every family $T$ of nondeterministic circuits of size $\poly(\ell)$ satisfies
\[
\Pr[T(U_{2\ell})=1]-\Pr[T(G(U_\ell))=1]\le\negl(\ell).
\]
The \emph{uniform super-bit assumption} states that a uniform super-generator exists. Compared with Rudich's conjecture it is stronger in one respect and weaker in another: the generator must be uniformly computable, but only superpolynomial hardness is required instead of hardness $2^{\ell^{b}}$. Neither statement is known to imply the other. Both follow from the statement that some super-bit in the sense of Rudich is computable in uniform polynomial time. Indeed, the hardness of a super-bit gives negligible advantage against every polynomial size, since a circuit of size $\ell^{c}$ is also a circuit of size at most $\ell^{c'}$ for every $c'\ge c$. And one bit of stretch extends to $\ell$ bits by the usual hybrid argument~\cite{Rudich97}: each hybrid step is a nondeterministic circuit with hardwired bits, and the gaps of the steps add up to the total gap in the same direction. The stretched generator is uniform if the super-bit is.

\begin{corollary}[Valiant--Vazirani is optimal on average under the uniform super-bit assumption]\label{cor:superbits}
Suppose a uniform super-generator $G$ exists. Let $\mu_1$ output $[G(x)=y]$ for $y=G(U_\ell)$, with $x$ as witness, and let $\mu_0$ output $[G(x)=y]$ for uniform $y\in\bits^{2\ell}$. Let $t=t(\ell)\ge1$ be polynomially bounded and computable in time $\poly(\ell)$. Then $\Pi_t(\mu_0,\mu_1)$ is a solved samplable ensemble of satisfiable circuits on $N=t(\ell+1)$ variables, and every polynomial-size isolator has
\[
\succI_I(\Pi_t,N)\le\frac{2}{t+1}+\negl(\ell).
\]
In particular:
\begin{enumerate}
\item For every $\varepsilon>0$ there is a solved samplable ensemble, defined at every length $N$, on which every polynomial-size isolator succeeds with probability at most $N^{-1+\varepsilon}$ at all large $N$, while Valiant--Vazirani achieves $\Omega(1/N)$. It is obtained by padding from $\Pi_t$ with $t=\ell^{K}$ and $K=\lceil1/\varepsilon\rceil$.
\item \emph{Stronger security.} Suppose that, for a rational constant $b\in(0,1]$ and all large $\ell$, every nondeterministic circuit of size at most $2^{\ell^{b}}$ has advantage at most $2^{-\ell^{b}}$ against $G$. Then there is a solved samplable ensemble, defined at every length $N$, on which every polynomial-size isolator succeeds with probability $O((\log N)^{2/b}/N)$. For $b=1$ this is $O((\log N)^2/N)$.
\item If $G$ is injective, the slots have at most one solution, and all these ensembles have affine solution sets.
\end{enumerate}
\end{corollary}
\begin{proof}
The sampler of $\mu_1$ knows the witness $x$ of its slot, and $G$ and $t$ are computable in polynomial time. So $\Pi_t$ is a solved samplable ensemble, by the remark after Definition~\ref{def:parent}. A uniform $y\in\bits^{2\ell}$ lies in the image of $G$ with probability at most $e=2^{-\ell}$. Let $I$ be an isolator of size $s_I$ with success $\sigma$ on $\Pi_t$. Theorem~\ref{thm:dtransfer} gives a nondeterministic circuit $T$ of size $\poly(s_I,N)$ that accepts a draw from $\mu_0$ more often than a draw from $\mu_1$, by at least $((t+1)\sigma-2)/(2t)-2^{-\ell}$. Composed with the map $y\mapsto[G(x)=y]$, it is a nondeterministic circuit $T'$ of size $\poly(s_I,N)$ on $\bits^{2\ell}$ with
\[
\Pr[T'(U_{2\ell})=1]-\Pr[T'(G(U_\ell))=1]\ \ge\ \frac{(t+1)\sigma-2}{2t}-2^{-\ell}.
\]
If $\alpha$ is an upper bound on the left side, this gives
\begin{equation}\label{eq:sbbound}
\sigma\le\frac{2}{t+1}+2\alpha+2^{1-\ell}.
\end{equation}
When $t$ and $s_I$ are polynomial in $\ell$, the circuit $T'$ has polynomial size and $\alpha$ is negligible, which proves the displayed bound of the corollary.

(1) We may assume $\varepsilon<1$, since $N^{-1+\varepsilon}\ge1$ otherwise. At a length $N\ge2$ let $\ell$ be the largest integer with $n(N):=\ell^K(\ell+1)\le N$, and pad $\Pi_t$ with $t=\ell^K$ from $n(N)$ to $N$ variables. For $\ell\ge2$ we have $N<(\ell+1)^K(\ell+2)\le2^{K+1}\ell^{K+1}$, so $N\le\poly(n(N))$. By the displayed bound, every polynomial-size isolator succeeds on $\Pi_t$ with probability at most $2/(t+1)+\negl(\ell)\le3\ell^{-K}$ for all large $\ell$, and by Lemma~\ref{lem:pad}(iii) the same bound holds on the padded ensemble at all large $N$. Since $K\varepsilon\ge1$ we have $(K+1)(1-\varepsilon)\le K-\varepsilon$, hence $N^{-1+\varepsilon}\ge2^{-K-1}\ell^{-K+\varepsilon}$, which exceeds $3\ell^{-K}$ for large $\ell$.

(2) At a length $N$ let $\ell$ be the least integer with $\ell\ge\lceil\log_2N\rceil^{2/b}$, which is computable in time polynomial in $\log N$ because $b$ is rational, and put $t=\lfloor N/(\ell+1)\rfloor$, which is at least $1$ for large $N$, and pad $\Pi_t$ from $t(\ell+1)$ to $N$ variables. At the finitely many lengths with $t=0$, and at $N=1$ in item~(1), the ensemble outputs the circuit $[x=0^N]$ with witness $0^N$. The sampler runs in time polynomial in $N$. By Lemma~\ref{lem:pad}(ii), an isolator of size $N^{O(1)}$ for the padded ensemble gives an isolator of size $N^{O(1)}$ for $\Pi_t$ with the same success $\sigma$. The circuit $T'$ then has size $N^{O(1)}$, which is below $2^{\ell^{b}}$ for large $N$ because $\ell^{b}\ge(\log_2N)^2$. So $\alpha\le2^{-\ell^{b}}\le N^{-\log_2N}$, and \eqref{eq:sbbound} with $t+1\ge N/(\ell+1)$ gives $\sigma\le2(\ell+1)/N+N^{-\omega(1)}=O((\log N)^{2/b}/N)$.

(3) is the remark after Definition~\ref{def:parent}, together with Lemma~\ref{lem:pad}(i).
\end{proof}

\paragraph{Rudich's conjecture as stated.} Corollary~\ref{cor:superbits} is not derived from Rudich's super-bit conjecture as stated, because that conjecture allows the generator to be computed by a nonuniform circuit family, while the samplers of $\mu_0$, $\mu_1$ and $\Pi_t$ evaluate $G$ and have to be uniform algorithms. If $G$ is computable only by polynomial-size circuits, the proof above still applies word for word to the distributions $\Pi_t(\mu_0,\mu_1)$, because Theorem~\ref{thm:dtransfer} uses the samplers of $\mu_0$ and $\mu_1$ only inside a nonuniform distinguisher. It then shows that every polynomial-size isolator succeeds with probability at most $2/(t+1)+\negl(\ell)$ on a family of distributions that is sampled by polynomial-size circuits. Such a family is not a samplable ensemble in the sense of this paper, and the bound does not refute $\SAvgIso(p)$ or $\AvgIso(p)$, which quantify over uniform samplers. So under Rudich's conjecture alone, the bounds of Corollary~\ref{cor:superbits} are obtained only for ensembles with nonuniform samplers, and the statements about Conjectures~A and~B below need the uniform super-bit assumption.

So, under the uniform super-bit assumption, $\SAvgIso(N^{-1+\varepsilon})$ fails for every $\varepsilon>0$. This is the conclusion of the hard direction of Conjecture~A at every threshold $1/(\log n)^a$, and indeed at $N^{-1+\varepsilon}$, without iO and without injectivity. The same ensemble refutes $\AvgIso(N^{-1+\varepsilon})$, which is the cryptographic half (B1) of Conjecture~B with the one-way function replaced by a uniform super-generator. Compared with Theorem~\ref{thm:main}, the assumption is stronger than a one-way function, since a uniform super-generator is in particular a pseudorandom generator, but the threshold is polynomial instead of logarithmic. Compared with Corollary~\ref{cor:io}, no obfuscation is used, and the ensemble is written in the clear: its hardness comes from the nondeterministic security of $G$, not from hiding the circuit.

\paragraph{Ordinary tests for solved slots.} When the satisfiable side is solved and has unique solutions, the nondeterministic test of Theorem~\ref{thm:dtransfer} can be replaced by an ordinary one of size $2^t\poly$, which is polynomial for $t=O(\log N)$.

\begin{lemma}[deterministic transfer]\label{lem:dettransfer}
Let $\mu_1$ be a samplable solved ensemble whose circuits have a second solution with probability at most $\delta$, and let draws from $\mu_0$ be satisfiable with probability at most $\delta$. Suppose no ordinary circuit of size $2^t\poly(N,s_I)$ distinguishes $\mu_0$ from $\mu_1$ with advantage more than $\tau$. Then every isolator of size $s_I$ satisfies
\[
\succI_I(\Pi_t,N)\le\frac2{t+1}+2\tau+(8t+2)\delta ,
\]
and $\Sol(H)$ is affine of dimension at most $t$ except with probability $2t\delta$.
\end{lemma}
\begin{proof}
Follow the proof of Theorem~\ref{thm:dtransfer}. At stage $j$ the test must decide whether some retained point has $b_i=c$. With the other slots fixed and their known witnesses hardwired, the points of $\Sol(H)$ with $b_i=c$ are determined by the at most $2^j$ tag strings of the other blocks, except with probability $2t\delta$ for extra solutions. The test evaluates the pruned circuit on these points and never needs a witness of the replaced slot. This changes the comparison by at most $\tau+4t\delta$, which gives $a_{j+1}\le2(q_{j+1}-q_j)+2\tau+(8t+2)\delta$; summing as before proves the bound. Each factor is a point or a pair of distinct tagged points, hence a line, so the product is affine.
\end{proof}

\begin{corollary}[solved affine ensembles from injective OWFs, without iO]\label{cor:affineinj}
If injective OWFs exist, then for every constant $A>0$ there is a solved samplable ensemble, defined at every length $N$ and with affine solution sets, on which every polynomial-size isolator succeeds with probability at most $2/(A\log_2N)$, for all large $N$.
\end{corollary}
\begin{proof}
For uniform $x,z\in\bits^s$, the slot is the circuit $[f(u)=f(x)]\wedge[\langle u,z\rangle=\beta]$ on the $s$ variables $u$, with $\beta=\langle x,z\rangle$ in $\mu_1$ (solved, with unique solution $x$) and $\beta=1\oplus\langle x,z\rangle$ in $\mu_0$ (unsatisfiable). So $\delta=0$, and Goldreich--Levin makes the two indistinguishable by polynomial-size circuits. Take $t=t(s)=\lceil2A\log_2s\rceil$, so that $2^t\le2s^{2A}$ is polynomial in $s$, and consider $\Pi_t(\mu_0,\mu_1)$ on $n(s)=t(s)(s+1)$ variables. By Lemma~\ref{lem:dettransfer} with negligible $\tau$, every polynomial-size isolator succeeds on it with probability at most $2/(t+1)+\negl(s)$, which is at most $1/(A\log_2s)$ for all large $s$, and every solution set is affine.

At a length $N\ge n(2)$ let $s\ge2$ be the largest integer with $n(s)\le N$, and pad $\Pi_t$ from $n(s)$ to $N$ variables; at smaller lengths the ensemble outputs the circuit $[x=0^N]$ with witness $0^N$. Then $N<n(s+1)\le s^2$ for large $s$, so $N$ is polynomial in $n(s)$ and $1/(A\log_2s)\le2/(A\log_2N)$. Lemma~\ref{lem:pad} carries the affine solution sets and the bound over to every large $N$.
\end{proof}
Section~\ref{sec:io} obtained hard affine ensembles from obfuscation and left open whether obfuscation is needed for them. Under injectivity it is not: Corollary~\ref{cor:affineinj} gives the hard direction of Conjecture~A for $a\le1$ on affine ensembles without obfuscation.

The inverse-logarithmic scale in Corollary~\ref{cor:affineinj} is sharp for relativizing arguments, even from one-way permutations: the companion paper~\cite{PartII} constructs an oracle relative to which a one-way permutation exists and every samplable ensemble is isolated with probability $\Omega(1/(\log N\log^\ast N))$. Corollary~\ref{cor:affineinj} uses only relativizing steps and rules out every fixed positive multiple of $1/\log N$.

\begin{remark}[what the transfer says in each world]\label{rem:worlds}
Read contrapositively, Theorem~\ref{thm:dtransfer} says that $\SAvgIso(p)$, or $\AvgIso(p)$, implies the following. For every pair of samplable ensembles, one on unsatisfiable and one on satisfiable circuits, some polynomial-size nondeterministic circuit (or, for uniform isolators, some public-coin protocol) accepts the unsatisfiable side with advantage $p/2-O(1/t)$. This is the distributional form of the worst-case conclusion ``unsatisfiability has small nondeterministic circuits''. The two worlds differ here. If OWFs do not exist, any two samplable ensembles with disjoint supports are already distinguishable by ordinary polynomial-size circuits at infinitely many lengths~\cite{Goldreich90}, and the same argument gives all large lengths if infinitely-often OWFs do not exist. So in these worlds the conclusion holds trivially and gives nothing about Pessiland. If OWFs exist, the conclusion is a strong statement: no samplable pair is hard for nondeterministic distinguishers. So the distributional transfer is a theorem about the cryptographic half (B1). The Pessiland half (B2) still needs hardness for decision problems whose two sides are not separately samplable; the companion paper~\cite{PartII} discusses this obstacle.
\end{remark}

\section{Conjecture~A without injectivity}\label{sec:general}
Corollary~\ref{cor:affineinj} uses injectivity only to make the complemented slot unsatisfiable. This section replaces injectivity by hashing: first under a regularity condition, then for arbitrary one-way functions at the high-success end, and finally for arbitrary fibers under subexponential hardness. No obfuscation is used. For a polynomial-time map $f_s$ on $s$ bits write $M(y)=|f_s^{-1}(y)|$.

\begin{proposition}[fiber estimates suffice]\label{prop:regular}
Let $f_s$ be one-way. Suppose there are integers $c,d\ge0$ and a polynomial-time computable integer $k(x)\in[0,s]$ such that, for uniform $X\in\bits^s$ and all large $s$,
\begin{align}
\Pr\bigl[\log_2M(f_s(X))>k(X)+c\log_2s\bigr]&\le s^{-d}/(\log_2s)^4,\label{eq:fibup}\\
\Pr\bigl[\log_2M(f_s(X))\ge k(X)-c\log_2s\bigr]&\ge s^{-d}/2.\label{eq:fiblow}
\end{align}
Then for every constant $A>0$ there is a solved samplable ensemble on which every polynomial-size isolator succeeds with probability at most $(2/A+o(1))/\log_2N$, and whose solution sets are affine except with probability $o(1/\log N)$. The reduction is uniform, and it maps a sequence of lengths on which $f_s$ is hard to a sequence of arities.
\end{proposition}
Only a polynomial fraction of the estimates has to be close from below. A regular function with known regularity qualifies, and so does a function with a known upper bound on its fiber sizes that is attained within a polynomial factor on a polynomial fraction of the inputs.
\begin{proof}
Let $L(j)=j+(c+d+5)\lceil\log_2s\rceil$, let $h$ be a random affine map over $\F_2$ with $L(s)$ output bits, and let
\[
F(x,h)=\bigl(f_s(x),\,k(x),\,h,\,h(x)_{1..L(k(x))}\bigr).
\]
\emph{Collisions.} Outside the event of~\eqref{eq:fibup}, pairwise independence bounds the probability that $(x,h)$ has a second preimage by $M(f_s(x))2^{-L(k(x))}\le s^{-d-5}$. So a random input of $F$ has a second preimage with probability at most $2s^{-d}/(\log_2s)^4$.

\emph{One-wayness on the near event.} We claim that every polynomial-size circuit outputs a preimage of $F(X,h)$, while the event of~\eqref{eq:fiblow} holds, with negligible probability. Fix $y$ and $j$ with $M(y)\ge2^j/s^c$. Let $p_j$ be the fraction of $f_s^{-1}(y)$ with $k(x)=j$, let $\mu=M(y)2^{-L(j)}$, and for a random $h$ and a uniform bucket $u\in\bits^{L(j)}$ let $Z$ be the number of $x\in f_s^{-1}(y)$ with $k(x)=j$ and $h(x)_{1..L(j)}=u$. Pairwise independence gives $\E Z^2\le p_j\mu+(p_j\mu)^2$. Conditioned on $f_s(X)=y$, the real distribution of $(h,u)$ on the event $k(X)=j$ has density $Z/\mu$ relative to the uniform one. So if $B$ is the event that the circuit answers correctly on $(y,j,h,u)$, the Cauchy--Schwarz inequality gives
\[
\Pr\bigl[B\wedge k(X)=j\mid f_s(X)=y\bigr]=\E_{h,u}\bigl[(Z/\mu)\one_B\bigr]\le\sqrt{(p_j/\mu+p_j^2)\Pr_{h,u}[B]},
\]
and $1/\mu$ is at most a fixed polynomial in $s$. A correct answer contains a preimage of $y$. So if the left side were noticeable after averaging over $y$ and summing over $j$, an inverter for $f_s$ would guess $j$ and feed the circuit a uniform bucket. We do not assume that the real bucket is dominated pointwise by a uniform one, which fails because of collisions.

\emph{Product.} Let $F'=F^{\otimes r}$ with $r=s^d\lceil\log_2s\rceil\lceil\log_2\log_2s\rceil$. Some coordinate satisfies~\eqref{eq:fiblow} except with probability $e^{-rs^{-d}/2}$, which is negligible. For each coordinate, inverting $F'$ while that coordinate satisfies~\eqref{eq:fiblow} has negligible probability by the claim, since the other coordinates can be sampled. So $F'$ is one-way, and a random input of $F'$ has a second preimage with probability $\delta\le2rs^{-d}/(\log_2s)^4=O(\log\log s/(\log s)^3)$.

\emph{Slots.} Use the slots $[F'(u)=F'(x')]\wedge[\langle u,z\rangle=\beta]$ of Corollary~\ref{cor:affineinj}, with $F'$ in place of $f$. Goldreich--Levin applies to $F'$, the solved slot has a second solution with probability at most $\delta$, and the complemented slot is satisfiable with probability at most $\delta$. At a length $N$ the sampler takes $s=\lfloor N^{1/C}\rfloor$, for a large constant $C$, and $t=\lceil A\log_2N\rceil$. It builds $\Pi_t$ from these slots, which has fewer than $N$ variables when $C$ is large, and pads it to $N$ variables. Here $2^t\le2N^A$ is polynomial, so Goldreich--Levin gives a negligible $\tau$ in Lemma~\ref{lem:dettransfer}. That lemma, applied through Lemma~\ref{lem:pad}(ii), gives the bound $2/(t+1)+2\tau+(8t+2)\delta$ at every large $N$, and $t\delta=o(1/\log N)$. Padding keeps the solution sets affine.
\end{proof}
If the estimate is a single unknown integer $k_s$ (for instance for a regular function of unknown regularity), the sampler can use the $s+1$ guesses at distinct arities $N=s^C+j$. Every guess gives a solved ensemble, and under nonuniform security the bound holds at the arities of the correct guess, so an eventual isolation guarantee still fails.

\begin{theorem}[one-way functions exclude high success]\label{thm:high}
Suppose that for some constant $\alpha>0$ every solved samplable ensemble has a uniform polynomial-time pruner with success at least $1-N^{-\alpha}$ at all large arities. Then no one-way function exists. This holds for security against uniform algorithms as well as against circuits, and even for functions that are one-way only along an infinite sequence of lengths on which every fixed efficient algorithm has negligible success.
\end{theorem}
\begin{proof}
Let $f_s$ be one-way and write $m(x)=\log_2M(f_s(x))$. Fix an integer $B$ with $B\alpha>12$ and let $N=s^B$. The sampler draws $x\in\bits^s$, a uniform $j\in\{0,\dots,s+10\lceil\log_2s\rceil\}$ and a random affine map $h:\bits^s\to\bits^j$, and outputs the circuit $[f_s(u)=f_s(x)]\wedge[h(u)=h(x)]$, padded to $N$ variables. It knows the solution $x$. At arities that are not of the form $s^B$ it outputs the circuit $[u=0^N]$ with witness $0^N$. Let $I$ be the assumed pruner. Given $x$ and a random tape $\lambda$, run this experiment at every $j$, with fresh hashes and pruner coins taken from $\lambda$, and let $k(x;\lambda)$ be the first $j$ at which the output of $I$ accepts $x$, capped at $s$, and $s$ if there is none. Since the guarantee is averaged over $j$, the probability that some run fails to isolate is $O(s^{1-B\alpha})$.

Given $f_s(x)$ and $h$, the point $x$ is uniform in its fiber, and a successful pruner accepts at most one point in each of the $2^j$ buckets. So for $j\le m(x)-9\log_2s$, the run at $j$ succeeds and accepts $x$ with probability at most $2^j/M(f_s(x))\le s^{-9}$. At $j^\ast=\lceil m(x)+9\log_2s\rceil$ the bucket of $x$ is a singleton except with probability $s^{-9}$, and a successful pruner must then accept $x$. Hence
\[
\Pr_{x,\lambda}\bigl[\,|k(x;\lambda)-m(x)|>10\log_2s\,\bigr]=O(s^{-8}).
\]
Replace $f_s$ by the map $(x,\lambda)\mapsto(f_s(x),\lambda)$, which is one-way and has the same fiber sizes. Its input length is $s'=s+|\lambda|$, a polynomial in $s$ whose degree depends on $B$ and on the running time of the pruner, so the error $O(s^{-8})$ need not be below $1/s'$. It is below $(\log_2s')^{-4}$, and that is enough: for this map $k$ is a deterministic polynomial-time estimate with values in $[0,s]\subseteq[0,s']$, and it satisfies \eqref{eq:fibup} and \eqref{eq:fiblow} at length $s'$ with $c=10$ and $d=0$, since $10\log_2s\le10\log_2s'$, the event of~\eqref{eq:fibup} has probability $O(s^{-8})\le(\log_2s')^{-4}$, and the event of~\eqref{eq:fiblow} has probability $1-O(s^{-8})\ge1/2$. The map is defined at the lengths $s'=s'(s)$ only. At an input length $m$ with $s'(s)\le m<s'(s+1)$, let it copy the last $m-s'(s)$ input bits to its output and act as above on the rest. This keeps the fiber sizes and one-wayness, $m$ is polynomial in $s$, and the same estimate $k$ satisfies \eqref{eq:fibup} and \eqref{eq:fiblow} at these lengths too. Proposition~\ref{prop:regular} gives a solved samplable ensemble on which every efficient pruner succeeds with probability $O(1/\log N)$. This contradicts the hypothesis. All reductions are uniform, and a sequence of hard lengths gives a sequence of arities.
\end{proof}
The proof uses high success to control the probability that a failed run accepts $x$. At low success a pruner can leave a whole large bucket untouched when it fails, and the estimate breaks down. So Theorem~\ref{thm:high} does not prove Conjecture~A at its proposed threshold.

\begin{corollary}[the high-success end of Conjecture~A]\label{cor:highA}
For uniform samplers and algorithms the following are equivalent.
\begin{enumerate}
\item[(i)] $\SAvgIso(1-N^{-\alpha})$ holds for some constant $\alpha>0$.
\item[(ii)] Every solved samplable ensemble has, for every polynomial $q$, a uniform search algorithm with error at most $1/q$ at all large lengths.
\item[(iii)] $\SAvgIso(1-1/q)$ holds for every polynomial $q$.
\end{enumerate}
\end{corollary}
\begin{proof}
(ii) gives (iii) as in Proposition~\ref{prop:A-easy}, and (iii) gives (i). For (i)$\Rightarrow$(ii), suppose a solved sampler has no such search algorithm for some $q$, and let $g$ map its random tape to its circuit; any preimage under $g$ yields a witness. For each finite list of clocked uniform algorithms there are infinitely many lengths at which all of them invert $g$ with probability below $1-1/q$. Otherwise, running the list and keeping the first verified answer would be the excluded algorithm. Taking longer lists at larger lengths gives one sequence of lengths along which every uniform algorithm eventually fails with probability at least $1/q$. Now take $k=\lceil nq(n)\rceil$ independent copies of $g$; at input lengths that are not of this form, the surplus input bits are copied to the output, which keeps the fiber sizes. Every uniform algorithm inverts this product with negligible probability along the sequence. Indeed, suppose an algorithm inverts it with probability $\eta\ge n^{-c}$ at infinitely many lengths of the sequence. Embed a single instance at a uniform position among $k-1$ fresh samples, and let $\delta$ be the mass of the instances whose embedded copy is inverted with probability below $\eta/(2k)$. Separating the products that contain no such instance from those in which such an instance is inverted gives $\eta\le(1-\delta)^k+\eta/2$, so $\delta\le\ln(2/\eta)/k<1/(2q)$ for large $n$, and repeating the embedding with verification inverts $g$ with probability above $1-1/q$. This is the easy case of direct-product theorems for verifiable puzzles~\cite{CHS05,IJK09}. Theorem~\ref{thm:high} excludes a map of this kind.
\end{proof}
So at success $1-N^{-\alpha}$, isolation of solved ensembles is equivalent to uniform search on them. Statement (ii) holds iff no io-OWF secure against probabilistic polynomial-time algorithms exists: Proposition~\ref{prop:A-easy} gives one direction, and for the other, a search algorithm for the solved ensemble of the circuits $[f(x)=f(r)]$ with uniform $r$ inverts $f$ at all large lengths. By~\cite{HILNO23}, in the form recalled in Section~\ref{sec:C}, the high-success end is therefore equivalent to average-case symmetry of information, without obfuscation. The open question is how far the premise of (i) can be weakened.

\begin{theorem}[arbitrary fibers under subexponential hardness]\label{thm:subexp}
Let $a>0$ and $\max\{1/2,a/(a+1)\}<\theta\le1$. Suppose a polynomial-time map $f_s$ on $s$ bits is inverted with probability at most $2^{-cs^\theta}$ by every circuit of size $2^{cs^\theta}$, for a constant $c>0$ and all large $s$. Then there is a uniform solved samplable ensemble on which, along an infinite sequence of arities, every polynomial-size pruner succeeds with probability $o((\log N)^{-a})$, and whose solution sets are affine with high probability along that sequence. So $\SAvgIso((\log N)^{-a})$ fails, even with nonuniform pruners. If $\theta=1$, then $\SAvgIso(N^{-\gamma})$ fails for some constant $\gamma>0$. There is no restriction on the fiber sizes.
\end{theorem}
\begin{proof}
All logarithms are to base two. The main argument covers every $\theta$ in the stated range. For $\theta=1$ other parameters give the stronger bound, as shown at the end.

\emph{Constants.} Fix rationals
\[
1-\theta<\beta<\frac{\theta}{\max(1,a)},\qquad1-\beta<\lambda<\theta,\qquad a\beta<\varrho<\theta .
\]
The first interval is nonempty because $\theta>1/2$ and $\theta>a/(a+1)$, and the other two because $\beta>1-\theta$ and $a\beta<\theta$.

\emph{A scale that carries most of the tail.} Let $w=\lceil s^\lambda\rceil$ and split $[0,s]$ into $B_0=O(s^{1-\lambda})$ consecutive intervals of width at most $w$ with integer endpoints, numbered upwards from zero. Let $\pi_i$ be the probability that $\log M(f_s(X))$ lies in the $i$-th interval, for uniform $X$, and let $T_i=\sum_{j\ge i}\pi_j$, so that $T_0=1$ and $T_{B_0}=0$. Let $i$ be the first index with $T_{i+1}\le s^{-6}T_i$. Then
\[
T_i\ge s^{-6i},\qquad\pi_i\ge(1-s^{-6})T_i,\qquad T_{i+1}\le2s^{-6}\pi_i .
\]
Let $k$ be the upper endpoint of this interval. The log fiber size lies in $[k-w,k]$ with probability at least $\pi_i$, and it exceeds $k$ with probability at most $2s^{-6}\pi_i$. Let $r$ be the power of two with $s/\pi_i\le r<2s/\pi_i$, and $e=\log r$. Then
\[
e=O(B_0\log s)=O(s^{1-\lambda}\log s)=o(s^\beta),
\]
because $1-\lambda<\beta$. The numbers $k$ and $e$ depend on $s$ only.

\emph{A hashed product.} Let $\ell=k+e+6\lceil\log s\rceil$, let $h$ be a random affine map from $\bits^s$ to $\bits^\ell$, and let
\[
F(x,h)=\bigl(f_s(x),\,h,\,h(x)\bigr),\qquad F'=F^{\otimes r}.
\]
The input length of $F'$ is $n'=r\cdot\poly(s)=2^{o(s^\beta)}$. We need two properties of $F'$.

First, a uniform input of $F'$ has a second preimage with probability at most $\delta=5s^{-5}$. Indeed, in a copy whose log fiber size is at most $k$, pairwise independence bounds the probability of a second preimage by $2^{k-\ell}\le2^{-e}s^{-6}$, and summed over the $r$ copies this is $s^{-6}$. Some copy has a larger fiber with probability at most $2rs^{-6}\pi_i\le4s^{-5}$.

Second, every circuit of size at most $2^{c's^\theta}$ inverts $F'$ with probability at most $2^{-c's^\theta}$, for $c'=\min(c,1)/5$ and all large $s$. To see this, consider first one copy. Fix $y$ with $M(y)\ge2^{k-w}$. For a random $h$ and a uniform bucket $u\in\bits^\ell$ let $Z$ be the number of $x\in f_s^{-1}(y)$ with $h(x)=u$, and let $\mu=M(y)2^{-\ell}$. Pairwise independence gives $\E Z^2\le\mu+\mu^2$. Conditioned on $f_s(X)=y$, the pair $(h,h(X))$ has density $Z/\mu$ relative to the uniform pair $(h,u)$. So if $G$ is the event that a given circuit outputs a preimage of $(y,h,u)$ under $F$, then by the Cauchy--Schwarz inequality
\[
\Pr\bigl[G\mid f_s(X)=y\bigr]=\E_{h,u}\bigl[(Z/\mu)\one_G\bigr]\le\sqrt{(1+1/\mu)\Pr_{h,u}[G]},
\]
and $1/\mu\le2^{\ell-k+w}=2^{w+e+6\lceil\log s\rceil}$. A preimage under $F$ contains a preimage of $y$ under $f_s$. Average over $y=f_s(X)$ in interval $i$ and use the concavity of the square root: for a circuit of size at most $2^{cs^\theta}/2$, the probability that it inverts $F(X,h)$ while $\log M(f_s(X))$ lies in interval $i$ is at most
\begin{equation}\label{eq:onecopy}
\sqrt{\bigl(1+2^{w+e+6\lceil\log s\rceil}\bigr)2^{-cs^\theta}}\le2^{-cs^\theta/3},
\end{equation}
since otherwise feeding the circuit a uniform pair $(h,u)$, and then fixing the best pair, would invert $f_s$ with probability above $2^{-cs^\theta}$. The exponent $w+e+6\lceil\log s\rceil$ is $o(s^\theta)$ because $\lambda<\theta$ and $\beta<\theta$. There is no pointwise domination of the real bucket by a uniform one, and none is needed. Now take a circuit of size at most $2^{c's^\theta}$ for $F'$. Some copy lies in interval $i$ except with probability $(1-\pi_i)^r\le e^{-s}$. For each copy, the event that the circuit inverts $F'$ while this copy lies in interval $i$ has probability at most $2^{-cs^\theta/3}$ by~\eqref{eq:onecopy}: the other copies can be sampled and then fixed, which adds $n'=2^{o(s^\beta)}$ to the size. So $F'$ is inverted with probability at most $e^{-s}+r2^{-cs^\theta/3}\le2^{-c's^\theta}$.

\emph{Slots and the transfer.} Use the slots of Corollary~\ref{cor:affineinj} with $F'$ in place of $f$: for a uniform input $x'$ of $F'$ and a uniform $z$, the slot is $[F'(u)=F'(x')]\wedge[\langle u,z\rangle=b]$, with $b=\langle x',z\rangle$ in $\mu_1$ and $b=1\oplus\langle x',z\rangle$ in $\mu_0$. The ensemble $\mu_1$ is solved by $x'$, its circuits have a second solution with probability at most $\delta$, and a draw from $\mu_0$ is satisfiable with probability at most $\delta$. Let $t+1$ be a power of two with $t=\Theta(s^\varrho)$, and consider $\Pi_t(\mu_0,\mu_1)$, padded to an arity $N$ with $\log N=\Theta(s^\beta)$. It fits, because $t(n'+1)=2^{o(s^\beta)}$.

Fix a pruner of size polynomial in $N$. The tests of Lemma~\ref{lem:dettransfer} have size $2^t\poly(N)=2^{O(s^\varrho+s^\beta)}=2^{o(s^\theta)}$. Suppose one of them distinguishes $\mu_0$ from $\mu_1$ with advantage $s^{-2}$. By Goldreich--Levin, with the loss stated in Section~\ref{sec:prelim}, there is an inverter for $F'$ with success $\poly(s^{-2}/n')=2^{-o(s^\beta)}$ and size $2^{o(s^\theta)}$, which contradicts the second property. So the lemma applies with $\tau=s^{-2}$, and the pruner succeeds with probability at most
\[
\frac2{t+1}+2s^{-2}+(8t+2)\delta=O(s^{-\varrho})=o\bigl((\log N)^{-a}\bigr),
\]
because $\varrho>a\beta$. The solution set is affine except with probability $2t\delta=o(1)$.

\emph{The sampler.} The sampler cannot compute $k$ and $e$, so it tries every guess at its own arity. A guess is a triple $(s,k,e)$ with $0\le k\le s$ and $0\le e\le s^2$; the true value of $e$ is below $s^2$ for large $s$. Let
\[
\mathrm{code}(s,k,e)=s^4+k(s^2+1)+e,\qquad N(s,k,e)=2^{2\lceil s^\beta\rceil}+\mathrm{code}(s,k,e).
\]
For $s\ge2$ the code lies in $[s^4,(s+1)^4)$, so it determines $s$, then $k$ as the quotient of $\mathrm{code}-s^4$ by $s^2+1$, and $e$ as the remainder. For large $s$ the code is smaller than $2^{2\lceil s^\beta\rceil}$, so the leading power of two of $N$ and the code are both recovered from $N$. Hence $(s,k,e)\mapsto N(s,k,e)$ is injective on large $s$ and decodable in time polynomial in $\log N$; the number $s$ itself must be part of the code, since $\lceil s^\beta\rceil$ does not determine it. At an arity $N=N(s,k,e)$ the sampler first computes the number of variables that the construction above needs for $f_s$, the guessed $k$ and $r=2^e$, with $t$ as above. This number is given by a formula in $s$ and $e$ and is found in time polynomial in $\log N$, without expanding the $r$ copies. If it exceeds $N$, and at all arities that are not of this form, the sampler outputs a trivial solved circuit. Otherwise it builds the construction and outputs the draw of $\Pi_t$ padded to $N$ variables, together with its known solution. This is one uniform solved samplable ensemble, it runs in time polynomial in $N$, and every guess gives solved circuits because the sampler knows $x'$. At the arities of the correct guesses the bound above holds, which proves the first statement.

\emph{The case $\theta=1$.} Take $w=\lceil c_1s\rceil$ for a rational $0<c_1<\min(c/4,1/2)$. Then $B_0=O(1)$, so $\pi_i\ge s^{-O(1)}$, the number $r$ is polynomial in $s$, and $e=O(\log s)$. The bound~\eqref{eq:onecopy} becomes $2^{-(c-c_1)s/2+O(\log s)}$, so $F'$ has polynomial input length and is inverted with probability $2^{-\Omega(s)}$ by circuits of size $2^{\Omega(s)}$. Use $t=\Theta(\sqrt s)$ and the arities $N=s^C+k(s^2+1)+e$, with $0\le k\le s$ and $0\le e\le s^2$, for a sufficiently large constant $C$. Here $s$ is recovered as the integer part of $N^{1/C}$, and then $k$ and $e$ as quotient and remainder; as before, the sampler builds the construction only after checking that it fits into $N$ variables. The tests have size $2^{O(\sqrt s)}$, so their advantage is negligible, and the pruner succeeds with probability $O(1/t+t\delta)=O(s^{-1/2})$, which is below $N^{-1/(3C)}$ for large $s$.
\end{proof}
For $a\le1$ the condition is $\theta>1/2$. This gives the conclusion of the hard direction of Conjecture~A, at infinitely many arities and on ensembles that are affine with high probability, from one-way functions with arbitrary fibers and no obfuscation, under subexponential rather than polynomial hardness.

\section{Black-box isolators on average}\label{sec:bb}
Dell, Kabanets, van Melkebeek and Watanabe~\cite{DKMW} showed that isolators that access the input only as an oracle cannot beat $O(1/n)$ in the worst case. The same holds on average, unconditionally, on an ensemble that a white-box isolator solves completely.

\begin{definition}
A \emph{$q$-query black-box isolator} is a randomized oracle algorithm $I$, of unbounded running time, that makes at most $q$ queries to the membership oracle of $H$ and outputs an oracle circuit $P$ that makes at most $q$ queries on each input. Its output is $H\wedge P^H$.
\end{definition}
Valiant--Vazirani and the isolator of Proposition~\ref{prop:flats-floor} are $0$-query black-box isolators.

\begin{definition}[clear random flats]\label{def:clear}
For $0\le d\le n$, the ensemble $\mathcal F_d$ draws $m\in\{0,\dots,d\}$ and a uniform affine $m$-flat $F\subseteq\F_2^n$, and outputs the circuit $[Ax=c]$, where $(A,c)$ is the reduced row-echelon description of $F$. The sampler outputs a point of $F$ as witness.
\end{definition}

\begin{theorem}\label{thm:bb}
Every $q$-query black-box isolator succeeds on $\mathcal F_d$ with probability at most
\[
\frac2{d+1}+2q\,2^{2d-n}.
\]
In particular, for $d=\lfloor n/3\rfloor$ and $q\le2^{n/4}$ the success is at most $6/n+2^{1-n/12}$, while Gaussian elimination gives a polynomial-time white-box isolator with success $1$, and a $0$-query isolator achieves $0.28/(d+1)$.
\end{theorem}
\begin{proof}
Fix the coins of $I$; the bound for random coins follows by averaging. Fix also $m$, and write $F=b+V$. In the \emph{ideal run}, every query of $I$ is answered $0$. Let $P$ be the circuit that $I$ outputs in the ideal run and $Q_0$ its queries. For each $x$, evaluate $P$ at $x$ with the oracle that answers $1$ on $x$ and $0$ elsewhere, and let $Q_x$ be the queries it makes and $R$ the set of $x$ that it accepts. The sets $Q_0$, $Q_x$ and $R$ are fixed and do not depend on $F$.

Consider the bad events $B_1$: $Q_0\cap F\ne\emptyset$; and $B_2$: some $x\in F$ has a query $y\in Q_x\setminus\{x\}$ with $y\in F$. If neither occurs, the real run of $I$ receives the same answers as the ideal run and outputs $P$. For every $x\in F$, the real evaluation of $P^H(x)$ receives the answers of its ideal evaluation, since $x\in F$ and its other queries lie outside $F$. Hence $\Sol(I(H))=F\cap R$.

A fixed point lies in $F$ with probability $2^{m-n}$, and two fixed distinct points both lie in $F$ with probability $2^{m-n}(2^m-1)/(2^n-1)\le2^{2(m-n)}$. So $\Pr[B_1]\le q2^{m-n}$ and, summing over the $2^n$ choices of $x$ and the $q$ choices of $y$, $\Pr[B_2]\le q2^{2m-n}$. Therefore
\[
\succI_I(\mathcal F_d,n)\le\frac1{d+1}\sum_{m=0}^d\Pr\bigl[|R\cap F_m|=1\bigr]+2q\,2^{2d-n}\le\frac2{d+1}+2q\,2^{2d-n},
\]
by the flag bound, Lemma~\ref{lem:flag}, applied with $S=\F_2^n$ to the fixed set $R$ and the uniform affine flats $F_m$. The white-box isolator solves $Ax=c$, finds a point $w$, and outputs $H\wedge[x=w]$. The last claim is Proposition~\ref{prop:flats-floor}(ii), whose proof uses only that the solution set is the flat.
\end{proof}

\begin{remark}
On average, as in the worst case, Valiant--Vazirani is optimal among black-box isolators, now against $2^{n/4}$ queries and on one explicit solved affine ensemble that is trivial for white-box isolators. Every non-trivial isolation guarantee in this paper, including both easy directions, therefore reads the circuit. Theorem~\ref{thm:io} is the complementary statement, under its assumptions: obfuscating random flats of hidden dimension at most $d$ (this is $\mathcal E_d$) makes every efficient white-box isolator as weak as a black-box one, up to the constant. Together they answer, for solved affine ensembles, whether the average-case threshold can separate black-box from white-box isolation: it can, by a factor $\Theta(n)$, and this is the gap that obfuscation closes up to a constant factor.
\end{remark}

\section{Count-estimating isolators}\label{sec:ce}
\begin{definition}
An isolator is \emph{count-estimating} if it has the form $H\mapsto H\wedge[h(x)=0^{\kappa(H)}]$, where $h$ is a fresh pairwise-independent hash and $\kappa$ is a probabilistic polynomial-time function of the circuit.
\end{definition}
The function $\kappa$ may read the circuit arbitrarily; only the shape of the output is restricted. Valiant--Vazirani is count-estimating with $\kappa$ independent of $H$. For a set of size $c$ and success target $p$, define the window
\[
W_c(p)=\bigl[\log_2c-\log_2(8/p),\ \log_2c+\log_2(2/p)\bigr].
\]
\begin{lemma}[window lemma]\label{lem:window}
If $\kappa\notin W_c(p)$, the success probability on a set of size $c$ is below $p/2$. Consequently, any count-estimating isolator with average success $p$ has $\Pr[\kappa\in W_{|\Sol(H)|}(p)]\ge p/2$.
\end{lemma}
\begin{proof}
Let $\mu=c2^{-\kappa}$. Outside the window either $\mu<p/2$, and then success $\le\mu$, or $\mu>8/p\ge2$, and then success $\le4/\mu<p/2$ by Lemma~\ref{lem:hash}(ii). Hence average success $\le\Pr[\kappa\in W]+p/2$.
\end{proof}

\begin{proposition}[high success]\label{prop:hash}
If every samplable ensemble of satisfiable circuits has, for every $q$, a count-estimating isolator with success $\ge1-1/q$, then $(\NP,\PSamp)\subseteq\HeurBPP$.
\end{proposition}
\begin{proof}
Given a samplable $D$ on circuits, apply the hypothesis to $H^+(b,x)=[b=0\wedge H(x)]\vee[b=1\wedge x=0]$, which has $|\Sol(H)|+1$ solutions. Let $\sigma(H)$ be the success probability on $H^+$ and $z(H)=\Pr[\kappa(H^+)=0]$. If $H$ is unsatisfiable, then $\kappa=0$ succeeds with certainty and $\kappa\ge1$ with probability $2^{-\kappa}\le1/2$, so $\sigma\le(1+z)/2$. If $H$ is satisfiable, $\kappa=0$ always fails, so $\sigma\le1-z$. Decide ``unsatisfiable'' iff the empirical frequency of $\kappa=0$ over $O(\log q)$ runs exceeds $1/2$. Apart from the sampling error, a wrong answer forces $\sigma(H)\le 3/4+o(1)$. By Markov's inequality applied to $1-\sigma$, this happens on at most a $5/q$ fraction of $D$.
\end{proof}

\paragraph{The tensor gadget.} Let $D$ be a samplable distribution on $m$-variable circuits and $f(H)=\one[\Sol(H)\ne\emptyset]$. For integer parameters $t\ge1$ and $\Delta\ge0$ put $W=t(m+1)+2\Delta+1$ and $a_i=2^i\cdot W$ for $i\in[t]$. The ensemble $D^+_t$ draws $H_1,\dots,H_t\sim D$ independently and outputs
\[
G(\vec b,\vec x,\vec z)=\bigwedge_{i=1}^t\Bigl([b_i=0\wedge H_i(x_i)]\ \vee\ [b_i=1\wedge x_i=0\wedge z_i=0]\Bigr),\qquad z_i\in\bits^{a_i}.
\]
Factor $i$ has $s_i2^{a_i}+1$ solutions, where $s_i=|\Sol(H_i)|$. So $G$ is always satisfiable, $D^+_t$ is samplable, and with $S=\{i:s_i\ge1\}$ and $A_S=\sum_{i\in S}a_i$,
\begin{equation}\label{eq:logc}
A_S\le\log_2|\Sol(G)|\le A_S+t(m+1).
\end{equation}
\begin{lemma}[decoding]\label{lem:decode}
The intervals $[A_S-\Delta,\ A_S+t(m+1)+\Delta]$, $S\subseteq[t]$, are pairwise disjoint. Hence, for every $p$ with $\log_2(8/p)\le\Delta$, any $\kappa\in W_{|\Sol(G)|}(p)$ determines $S=f^{t}(H_1,\dots,H_t)$, and $S$ can be computed from $\kappa$ in polynomial time.
\end{lemma}
\begin{proof}
For $S\ne S'$, let $i$ be the largest index in $S\triangle S'$, say $i\in S$. Then $A_S-A_{S'}\ge a_i-\sum_{j<i}a_j=2W>t(m+1)+2\Delta$. A value $\kappa\in W_c(p)$ with $c=|\Sol(G)|$ lies in the interval of the true $S$ by~\eqref{eq:logc}, since $\log_2(2/p)\le\log_2(8/p)\le\Delta$.
\end{proof}
The number of variables of $G$ is $\sum_i(m+1+a_i)\le2^{t+2}W$.

\begin{lemma}[direct product]\label{lem:dp}
Let $D$ be the uniform distribution on $\bits^n$, let $f$ be a Boolean function on $\bits^n$, and let $0<\delta\le1/2$. Suppose every circuit of size $s$ errs on at least a $\delta$ fraction of $D$, where $s\le2^n\delta^2/(32n)$. Then every circuit of size $s\cdot\poly(\varepsilon/(tn))$ computes $f^{t}$ correctly on at most a $(1-\delta)^t+\varepsilon$ fraction of $D^t$.
\end{lemma}
\begin{proof}
Holenstein's hard-core lemma with optimal density~\cite[Lemma~2.1]{Holenstein05} (see also~\cite{BHK09}) applies to predicates that every circuit of size $s$ computes with probability at most $1-\delta$, for $s$ in the range assumed here. It gives a set of density at least $2\delta$ on which every circuit of size $s\gamma^2/(32n)-O(1)$ agrees with the predicate with probability less than $(1+\gamma)/2$. Take $\gamma=\varepsilon/t$, apply the conclusion also to negated circuits, and let $M:\bits^n\to\{0,1\}$ be the indicator of the set. Then $\E_D[M]\ge2\delta$, and every circuit $P$ of size $s'=s\cdot\poly(\varepsilon/(tn))$ satisfies
\[
\Bigl|\E_{x\sim D}\bigl[M(x)\bigl(\one[P(x)=f(x)]-\tfrac12\bigr)\bigr]\Bigr|\le\varepsilon/t .
\]
Fix a circuit $C$ of size at most $s'$ minus the size of the wiring below, with $t$ outputs. For $0\le j\le t$, hybrid $j$ draws $x_1,\dots,x_t\sim D$ and labels $\ell_i=f(x_i)$, except that for each $i\le j$, independently with probability $M(x_i)$, the label $\ell_i$ is replaced by a uniform bit. Let $\pi_j=\Pr[C(\vec x)=\vec\ell\,]$ in hybrid $j$, so $\pi_0$ is the success of $C$ on $f^t$.

Hybrids $j-1$ and $j$ differ only in coordinate $j$. Fix the other coordinates, their coins and labels, so as to maximise $|\pi_j-\pi_{j-1}|$. Let $a(x)$ be $C$'s $j$-th output on input $x$ in coordinate $j$ and $g(x)\in\{0,1\}$ indicate that its other outputs match the fixed labels. Then
\[
\pi_{j-1}-\pi_j=\E_{x\sim D}\bigl[M(x)\,g(x)\bigl(\one[a(x)=f(x)]-\tfrac12\bigr)\bigr].
\]
Let $P_b(x)=a(x)$ if $g(x)=1$ and $P_b(x)=b$ otherwise. Averaged over $b\in\bits$, the terms with $g(x)=0$ contribute $0$, so one of $P_0,P_1$ or their negations has $M$-advantage at least $|\pi_{j-1}-\pi_j|$. These are circuits of size at most $s'$, so $|\pi_{j-1}-\pi_j|\le\varepsilon/t$.

In hybrid $t$, given $\vec x$, the labels are independent and $\ell_i$ is uniform with probability $M(x_i)$. So $C$ is correct on coordinate $i$ with conditional probability at most $1-M(x_i)/2$, and
\[
\pi_t\le\E\prod_{i=1}^t\Bigl(1-\frac{M(x_i)}2\Bigr)=\Bigl(1-\frac{\E_D[M]}2\Bigr)^t\le(1-\delta)^t .
\]
Hence $\pi_0\le(1-\delta)^t+\varepsilon$.
\end{proof}

\begin{theorem}\label{thm:ce}
Fix $\varepsilon\in(0,1)$. Suppose that for every samplable ensemble of satisfiable circuits on $N$ variables there is a count-estimating isolator with success at least $N^{-1+\varepsilon}$, for all large $N$. Then $(\NP,\PSamp)\subseteq\HeurPpoly$.
\end{theorem}
\begin{proof}
Fix $L\in\NP$ with a verifier $V$ whose witnesses have length $m=m(n)$, where $m$ is nondecreasing and $n\le m(n)\le n^{c}$ for a constant $c\ge1$; this can be arranged by padding witnesses. For $y\in\bits^n$ let $H_y=V(y,\cdot)$, a circuit on $m$ variables, so that $f(H_y)=L(y)$, and let $D_n$ be the distribution of $H_y$ for uniform $y$. Put
\[
\gamma=2c/\varepsilon,\qquad t=\lfloor\gamma\log_2n\rfloor,\qquad \eta=\varepsilon/6,\qquad \Delta=\lceil(\gamma+c+2)\log_2n\rceil .
\]
With these parameters $n^\gamma/2\le2^{t}\le n^\gamma$ and $W=t(m+1)+2\Delta+1=O(n^c\log n)$. The gadget $D^+_t$ has at most $2^{t+2}W$ variables, and we pad it to exactly $N=N(n)=2^{t+2}W+n$ variables. Then $N(n)$ is strictly increasing and $N\le n^{\gamma+c+o(1)}$, so the padded gadgets form one samplable ensemble of satisfiable circuits, defined at the lengths $N(n)$ and trivial at the other lengths. Put $p=N^{-1+\varepsilon}$. For large $n$ we have $\log_2(8/p)\le\Delta$, because $N\le n^{\gamma+c+1}$. Run the hypothesised isolator's $\kappa$ on the padded $G\sim D^+_t$ and decode as in Lemma~\ref{lem:decode}; padding does not change the number of solutions. By Lemma~\ref{lem:window}, this randomized polynomial-size circuit, which receives $y_1,\dots,y_t$, outputs $f^{t}(H_{y_1},\dots,H_{y_t})=(L(y_1),\dots,L(y_t))$ with probability at least $p/2$. Fix its coins nonuniformly.

Suppose every circuit of a suitable polynomial size errs on at least a $\delta=1/2-\eta$ fraction of the inputs $y\in\bits^n$. Lemma~\ref{lem:dp}, applied to $L$ on $\bits^n$ with error $p/4$, bounds the decoder's success by $(1/2+\eta)^t+p/4$. Since $\log_2(1+2\eta)\le2\eta/\ln2<3\eta$,
\[
\Bigl(\frac12+\eta\Bigr)^t\le2\,n^{-\gamma(1-\log_2(1+2\eta))}\le2\,n^{-\gamma(1-\varepsilon/2)}=2\,n^{-(2c/\varepsilon-c)},
\]
while
\[
\frac p4=\tfrac14N^{-(1-\varepsilon)}\ge n^{-(c+2c/\varepsilon)(1-\varepsilon)-o(1)}=n^{-(2c/\varepsilon-c-c\varepsilon)-o(1)} .
\]
So $(1/2+\eta)^t+p/4<p/2$ for large $n$, a contradiction. Hence for all large $n$ there are polynomial-size circuits that compute $L$ on a $1/2+\varepsilon/6$ fraction of uniform inputs of length $n$. This holds for every $L\in\NP$.

By O'Donnell's hardness amplification within $\NP$~\cite{ODonnell04} (see also~\cite{HVV06}), in contrapositive form, every $(L,U)$ with $L\in\NP$ then has polynomial-size circuits with error $1/q(n)$ for every polynomial $q$. That theorem turns an $\NP$ language that is $1/\poly$-hard for circuits into an $\NP$ language that is $(1/2-n^{-\Omega(1)})$-hard. The nonuniform Impagliazzo--Levin theorem~\cite{IL90} extends the conclusion from the uniform distribution to $\PSamp$.
\end{proof}

\begin{remark}\label{rem:ce}
(i) If $p=1/\mathrm{polylog}(n)$, the first step alone, with $\gamma=1/2$, already gives circuits with error $O(\log\log n/\log n)$ for every $\NP$ language on uniform inputs, without amplification. (ii) Impagliazzo's original hard-core lemma~\cite{Imp95hc}, with density $\delta$, gives $(1-\delta/2)^t$ in Lemma~\ref{lem:dp}. With it the same argument only reaches success $N^{-c}$ for $c<1/(4\ln2)$, because the error it certifies cannot go below $1/4$. The optimal density is what makes the threshold meet Valiant--Vazirani. (iii) A uniform conclusion is obtained in Section~\ref{sec:menu} by a different route, which encodes a linear measurement in the count and decodes it without labelled examples. (iv) The argument uses only that the success of $H\wedge[h(x)=0^k]$ on a set depends on the set through its size. Isolators $H\wedge P$ with $P$ drawn from an arbitrary samplable family $\mathcal Q_{\kappa(H)}$ do not have this property, and Theorem~\ref{thm:menu} extends the conclusion to them when $\kappa$ has polynomially many values. (v) Pairwise independence is used only through Lemma~\ref{lem:hash}, that is, through the first two moments of the number $Z$ of survivors. If a family of restrictions $R_k$, indexed by $k$, satisfies $\mu/A\le\E Z\le A\mu$ and $\operatorname{Var}Z\le B\,\E Z$ for $\mu=c2^{-k}$ and constants $A,B$, then the window lemma holds with $8/p$ and $2/p$ replaced by $O(AB/p)$, and Theorem~\ref{thm:ce} holds for isolators $H\wedge R_{\kappa(H)}$ with the same proof. Examples are restrictions $[Lx=b]$ with $L$ a uniformly random onto map, which are not pairwise independent.
\end{remark}

\section{Arbitrary filters and a uniform conclusion}\label{sec:menu}
This section removes three restrictions of Theorem~\ref{thm:ce}: the filter may be an arbitrary set, the conclusion is uniform, and only solved ensembles are needed. Two ideas make this possible. A random affine change of coordinates makes the success of \emph{every} filter set depend only on its density. A count that encodes a random linear measurement $\langle r,b\rangle$ modulo a large prime can then be decoded by a $q$-ary Goldreich--Levin argument, without labelled examples, and verification removes the wrong candidates.

\begin{definition}[menu isolators]\label{def:menu}
A \emph{menu isolator} draws a tape $\rho$ independently of its input, computes a label $k=k(H,\rho)$ by reading $H$ arbitrarily, and outputs $H\wedge P_{\rho,k}$, where the filter circuit $P_{\rho,k}$ is computed from $(\rho,k)$ alone. Write $A_{\rho,k}\subseteq\bits^N$ for the set that $P_{\rho,k}$ accepts; it is otherwise arbitrary. For each tape at most $K(N)=N^{O(1)}$ labels occur. The label map is part of the isolator, so $k(H,\rho)$ can be computed from $(H,\rho)$ in polynomial time, and the filter never sees $H$ except through the label.
\end{definition}
Up to a loss of $2^{-N}$ in success, every count-estimating isolator is a menu isolator. Put a fresh hash for every length up to $2N$ on the tape, use the label $\kappa(H)$ when $\kappa(H)\le2N$, and use one further label, whose filter accepts nothing, when $\kappa(H)>2N$. A hash of length more than $2N$ leaves some point of $\Sol(H)$ with probability less than $2^N2^{-2N}=2^{-N}$, so the change lowers the success by less than $2^{-N}$. Since $N^{-1+\varepsilon}-2^{-N}\ge N^{-1+\varepsilon/2}$ for large $N$, count-estimating isolators with success $N^{-1+\varepsilon}$ give menu isolators that satisfy the hypothesis of Theorem~\ref{thm:menu} with $\varepsilon/2$. Isolators $H\wedge P$ with $P\sim\mathcal Q_{\kappa(H)}$ are menu isolators whenever $\kappa$ has polynomially many values. An oracle in the companion paper~\cite{PartII}, with perfect isolation and hard uniform search, shows that some restriction on the information passed to the filter is needed for any relativizing argument.

\begin{lemma}[random coordinates]\label{lem:coords}
Let $S\subseteq\bits^N$ and let $g$ be a uniform invertible affine map of $\F_2^N$. For every fixed $A\subseteq\bits^N$ of density $\theta$, the variable $Z=|g(S)\cap A|$ has $\E Z=\mu:=|S|\theta$ and $\operatorname{Var}Z\le\mu$. Hence $\Pr[Z=1]\le\min(\mu,4/\mu)$.
\end{lemma}
\begin{proof}
$g$ maps each point to a uniform point and each pair of distinct points to a uniform ordered pair of distinct points. So two membership indicators have covariance $\frac{|A|(|A|-1)}{2^N(2^N-1)}-\theta^2\le0$. The last claim is Chebyshev's inequality, as in Lemma~\ref{lem:hash}.
\end{proof}

\begin{lemma}[$q$-ary list decoding without labels]\label{lem:qary}
Let $\ell$ be a prime, $b\in\bits^M$, and $F$ a randomized procedure on $\F_\ell^M$ with at most $K$ possible outputs. Suppose some map $d$ satisfies $\Pr_{r,F}[d(F(r))=\langle r,b\rangle]\ge1/\ell+\eta$ for uniform $r$. Then a randomized procedure with oracle access to $F$, running in time polynomial in $M,\ell,K,1/\eta$, outputs a list containing $b$ with probability at least $3/4$. It needs neither $d$ nor any value $\langle r,b\rangle$.
\end{lemma}
\begin{proof}
Put $L(r)=\langle r,b\rangle$. Summing $\Pr[F(r)=k,\,L(r)=d(k)]-\Pr[F(r)=k]/\ell$ over the labels $k$ gives at least $\eta$, so some $k$ and $a\in\F_\ell$ have
\[
\Pr[F(r)=k,\ L(r)=a]-\Pr[F(r)=k]/\ell\ \ge\ \eta/K. \tag{$\ast$}
\]
Let $h\ge2$ be least with $T=\ell^{h-1}\ge4MK^2/\eta^2$, and draw uniform $u_1,\dots,u_h\in\F_\ell^M$. For each $i\in[M]$ and $\lambda\in\Lambda=\{1\}\times\F_\ell^{h-1}$ draw a fresh uniform $\alpha_{i,\lambda}\in\F_\ell$ and record $k_{i,\lambda}=F\bigl(\sum_j\lambda_ju_j+\alpha_{i,\lambda}e_i\bigr)$. For every $z\in\F_\ell^h$, every observed label $k$ and every $a\in\F_\ell$, output the vector whose $i$-th bit is the $v\in\bits$ maximising $\sum_{\lambda\in\Lambda}\one[k_{i,\lambda}=k]\,\one[\langle\lambda,z\rangle+\alpha_{i,\lambda}v=a]$.

Consider the guess $z_j=L(u_j)$ and the pair from $(\ast)$. Since $\lambda_1=1$, each query $r=\sum_j\lambda_ju_j+\alpha e_i$ is uniform and independent of $\alpha$, and $L(r)=\langle\lambda,z\rangle+\alpha b_i$. For $v=b_i$ the summand is $\one[F(r)=k,\,L(r)=a]$. For $v\ne b_i$ it is $\one[F(r)=k]\,\one[L(r)\pm\alpha=a]$, whose expectation is $\Pr[F(r)=k]/\ell$ because $\alpha$ is uniform and independent of $(r,F(r))$. So the expected score difference is at least $\eta/K$ per summand. Distinct $\lambda\in\Lambda$ give pairwise independent queries, so by Chebyshev's inequality coordinate $i$ is wrong or tied with probability at most $K^2/(T\eta^2)\le1/(4M)$. A union bound over $i$ finishes the proof, and $\ell^h=\ell T$ is polynomial.
\end{proof}

\begin{theorem}[uniform conclusion for menu isolators]\label{thm:menu}
Fix $\varepsilon\in(0,1)$. Suppose every samplable solved ensemble of satisfiable circuits has a uniform menu isolator with success at least $N^{-1+\varepsilon}$ at all large $N$. Then $(\NP,\PSamp)\subseteq\HeurBPP$. With nonuniform menu isolators, $(\NP,\PSamp)\subseteq\HeurPpoly$.
\end{theorem}
\begin{proof}
\emph{Measurement gadget.} Take circuits $E_1,\dots,E_M$ on $m$ variables with $s_i=|\Sol(E_i)|$ and $b_i=\one[s_i>0]$, a prime $\ell$, $r\in\F_\ell^M$ (integer representatives in $[0,\ell)$), and $W\ge8M(m+1)$ divisible by $8$. Factor $i$ has a tag bit, an $m$-bit string and $(\ell-1)W$ extra bits. Tag $0$ accepts only the all-zero string. Tag $1$ requires $E_i$, leaves the first $Wr_i$ extra bits free and fixes the rest to zero. The conjunction $G$ of the factors is satisfied by the all-zero assignment, and its count $C=\prod_i(1+s_i2^{Wr_i})$ satisfies
\[
WD\le\log_2C\le WD+M(m+1)\le WD+W/8,\qquad D=\sum_ir_ib_i\in\mathbb Z,
\]
so $D\bmod\ell=\langle r,b\rangle$. The gadget is first padded to $N$ variables, with the value of $N$ fixed below, and we keep the name $G$ for the padded circuit; padding does not change the count $C$. The instance is $H=G\circ g^{-1}$ for a uniform invertible affine map $g$ of $\F_2^N$, which acts on all $N$ variables, and the sampler outputs the witness $g(0)$. The sampler draws $g$ by rejection as in Section~\ref{sec:io}: it tries up to $16(N+1)$ uniform matrices and takes the first invertible one, and the identity if all fail. So its $g$ is uniform except with probability at most $2^{-N}$, which changes each probability below by at most $2^{-N}=o(1/\ell)$. Densities below are taken in $\bits^N$.

\emph{Labels carry the measurement.} Fix a tape $\rho$ and set $d_\rho(k)=\lfloor-\log_2\theta_{\rho,k}/W+1/2\rfloor\bmod\ell$, with $\theta_{\rho,k}$ the density of $A_{\rho,k}$. If $|\log_2\mu|\le W/4$, where $\mu=C\theta_{\rho,k}$, then $-\log_2\theta_{\rho,k}\in[WD-W/4,WD+3W/8]$ and the rounding gives $d_\rho(k)=\langle r,b\rangle$. If $|\log_2\mu|>W/4$, Lemma~\ref{lem:coords} bounds the probability of success with this label by $4\cdot2^{-W/4}$. A union bound over the $K$ labels, taken for fixed $\rho$ before the selector sees $g$, gives
\[
\Pr_g\bigl[\text{success and }d_\rho(k(H,\rho))\ne\langle r,b\rangle\bigr]\le4K2^{-W/4}.
\]

\emph{Encoding witnesses.} Let $V$ be an $\NP$ verifier with witnesses of length $m$, $D_n$ samplable, and $q$ a polynomial. Draw $t=\lceil nq(n)\rceil$ instances $x$. For each, and for each $j=2,\dots,m+2$, make $n$ trials with a random affine hash $h:\bits^m\to\bits^j$, and include the $m$ circuits $[V(x,w)=1]\wedge[h(w)=0^j]\wedge[w_i=1]$. Call the batch $Y$; there are $M=tn(m+1)m$ circuits. By Lemma~\ref{lem:hash}, except with probability $t(13/16)^n$, every yes-instance has a trial that leaves one witness, whose bits are the corresponding $b_i$. So $b=b(Y)$ yields verified witnesses for all yes-instances, and any list of candidates for $b$ can be checked with $V$.

\emph{Parameters.} Put $W=8nM(m+1)$, choose $D_0$ with $3M(W+m+1)\le n^{D_0}$, then $B$ with $(B+D_0)(1-\varepsilon)<B$, a prime $\ell\in[n^B,2n^B]$, which the sampler finds by exhaustive search, and pad to $N=n^{B+D_0}$. This is possible because before padding $G$ has $M(1+m+(\ell-1)W)\le\ell M(W+m+1)\le\frac23n^{B+D_0}$ variables. Then $N^{-1+\varepsilon}>20/\ell$ eventually and $4K2^{-W/4}=o(1/\ell)$. This defines one samplable solved ensemble (trivial solved circuits elsewhere).

\emph{Decoding.} For fixed $(Y,\rho)$ let $F(r)$ draw $g$, build $H$ from $Y$ and $r$, and return $k(H,\rho)$. By the hypothesis and the bound above, $\E_{Y,\rho}\Pr_{r,F}[d_\rho(F(r))=\langle r,b(Y)\rangle]\ge16/\ell$, so with probability at least $12/\ell$ over $(Y,\rho)$ the inner probability is at least $4/\ell$. On those pairs Lemma~\ref{lem:qary} with $\eta=1/\ell$ lists $b(Y)$ with probability $3/4$. Hence a uniform procedure finds verified witnesses for all yes-instances of a fresh batch with probability at least $2/\ell$.

\emph{From batches to single instances.} Embed a given $x$ at a uniform position among $t-1$ fresh draws, and let $u(x)$ be the probability that it is solved ($u(x)=1$ for no-instances, since only verified witnesses are accepted). With $\delta=\Pr_{D_n}[u(x)<1/(2\ell t)]$, we get $2/\ell\le(1-\delta)^t+1/(2\ell)$, so $\delta\le\ln\ell/t<1/q(n)$ eventually. Repeating $\lceil2\ell t\ln4\rceil$ times solves the remaining yes-instances with probability $3/4$ and never errs on no-instances. This is a $\HeurBPP$ algorithm with error $1/q$, and search as well. With nonuniform isolators the same proof gives circuits.
\end{proof}

\begin{remark}
Theorem~\ref{thm:menu} contains Theorem~\ref{thm:ce}: count-estimating isolators are menu isolators up to a loss of $2^{-N}$ in success, as noted after Definition~\ref{def:menu}, and the hypothesis is needed only on solved ensembles. It also makes the conclusion uniform, without a hard-core lemma or hardness amplification. We keep Section~\ref{sec:ce} for its simpler gadget, which the discussion of Conjecture~B in~\cite{PartII} refers to.
\end{remark}

\section{Symmetry of information}\label{sec:C}
Hirahara, Ilango, Lu, Nanashima and Oliveira~\cite{HILNO23} relate one-way functions to symmetry of information for the probabilistic time-bounded complexity $\mathrm{pK}^t$. In their Theorem~1, one-way functions are secure against probabilistic polynomial-time algorithms, and the theorem states that io-OWFs of this kind do \emph{not} exist if and only if the following statement holds, which we call \emph{average-case symmetry of information}: for every polynomial-time samplable family of distributions $D_n$ on pairs of $n$-bit strings and every polynomial $q$ there is a polynomial $p$ such that, for every computable time bound $t\ge p$ and all large $n$,
\[
\Pr_{(x,y)\sim D_n}\Bigl[\mathrm{pK}^{t}(x,y)\ \ge\ \mathrm{pK}^{t}(x\mid y)+\mathrm{pK}^{t}(y)-\log t\Bigr]\ \ge\ 1-\frac1{q(n)} .
\]
So the length quantifiers are fixed on both sides: infinitely many lengths for the one-way function, all large lengths for symmetry of information.
\begin{corollary}\label{cor:C}
If average-case symmetry of information holds, then $\SAvgIso(1-1/q)$ holds for every polynomial $q$: every solved samplable ensemble, affine or not, has a probabilistic polynomial-time isolator with success at least $1-1/q(n)$ at all large $n$.
\end{corollary}
\begin{proof}
By~\cite{HILNO23}, the hypothesis implies that no io-OWF secure against probabilistic polynomial-time algorithms exists. Apply Proposition~\ref{prop:A-easy} with $\mathcal C$ the class of probabilistic polynomial-time algorithms.
\end{proof}
With obfuscation the bridge goes both ways, and it exposes a gap in the possible isolation thresholds. In the next theorem $\mathcal C$ is the class of probabilistic polynomial-time algorithms or the class of polynomial-size circuit families, and OWFs, io-OWFs and isolators are taken for $\mathcal C$, as in Section~\ref{sec:prelim}. For a constant $K\ge16$ let $\mathcal E^K$ be the ensemble $\mathcal E_d$ of Section~\ref{sec:io}, taken at all lengths $n\ge3$ as described before Corollary~\ref{cor:io-all}, with $d(n)=\min\{\lfloor n/3\rfloor,\lceil K\log_2n\rceil\}$; at $n\le2$ it outputs the circuit $[x=0^n]$ with witness $0^n$. So at a length $n=3v+r$ with $r\in\{0,1,2\}$, an instance of $\mathcal E^K$ is an obfuscated flat on $3v$ variables, of hidden dimension at most $d(n)$, together with $r$ further variables that are fixed to zero. The ensemble depends on the padding size of Section~\ref{sec:io}. By Proposition~\ref{prop:flats-floor} and Lemma~\ref{lem:pad}(i), for every padding size $\mathcal E^K$ is, at every length, a solved samplable ensemble all of whose solution sets are affine, and by Corollary~\ref{cor:io-all} the generic isolator succeeds on it with probability at least $0.28/(d(n)+1)$ at every $n\ge3$.
\begin{theorem}[a dichotomy under iO]\label{thm:dichotomy}
Assume an iO that is secure against size $T$ for every polynomial $T$. Let $\mathcal C$ be the class of probabilistic polynomial-time algorithms or the class of polynomial-size circuit families. Then exactly one of the following two cases holds.
\begin{enumerate}
\item \emph{No io-OWF for $\mathcal C$ exists.} Then for every solved samplable ensemble and every polynomial $q$ some isolator in $\mathcal C$ has success at least $1-1/q(n)$ at all large $n$.
\item \emph{An io-OWF for $\mathcal C$ exists.} Then there is a polynomial $s_0$ such that for every polynomial padding size $s\ge s_0$, every constant $K\ge16$ and every isolator $I$ in $\mathcal C$,
\[
\succI_I(\mathcal E^K,n)<\frac{8}{K\log_2n}\qquad\text{at infinitely many }n .
\]
If an OWF for $\mathcal C$ exists, the inequality holds at all large $n$, whether or not $n$ is a multiple of three.
\end{enumerate}
The hypotheses of the two cases are complementary, so no case is left out, and their conclusions exclude each other. Consequently, for probabilistic polynomial-time algorithms the following are equivalent.
\begin{enumerate}
\item[(a)] Average-case symmetry of information holds.
\item[(b)] No io-OWF secure against probabilistic polynomial-time algorithms exists.
\item[(c)] $\SAvgIso(1-1/q)$ holds for every polynomial $q$.
\item[(d)] For some constant $\varepsilon>0$, every solved samplable ensemble with affine solution sets has a probabilistic polynomial-time isolator with success at least $\varepsilon/\log_2n$ at all large $n$.
\item[(e)] For some constant $K\ge16$ and every polynomial padding size, $\mathcal E^K$ has a probabilistic polynomial-time isolator with success at least $8/(K\log_2n)$ at all large $n$.
\end{enumerate}
Statements (b) to (e) are also equivalent to one another when ``probabilistic polynomial-time algorithm'' is replaced throughout by ``polynomial-size circuit family''.
\end{theorem}
\begin{proof}
\emph{Case 1} is Proposition~\ref{prop:A-easy}; its isolator is an algorithm or a circuit family according to $\mathcal C$.

\emph{Case 2.} Let $f$ be an io-OWF for $\mathcal C$; if an OWF for $\mathcal C$ exists, let $f$ be one. Let $G_k$, with seed length $\ell(k)$, be the generators that~\cite{HILL99} builds from $f$, as recalled in Section~\ref{sec:prelim}. For each $v$ let $k=k(v)$ be the largest $k$ with $\ell(k)\le v$, and let $G:\bits^v\to\bits^{2v}$ apply $G_k$, stretched to $2v$ bits, to the first $\ell(k)$ bits of its input. Let $s_0$ be the size of the gadgets that the proof of Theorem~\ref{thm:io} builds from $G$, and fix $s\ge s_0$, $K\ge16$ and $I$ in $\mathcal C$.

\emph{One residue.} Fix $r\in\{0,1,2\}$ and put $d_r(v)=d(3v+r)$. For large $v$ this is $\lceil K\log_2(3v+r)\rceil$, so $16\le d_r(v)\le v$, and $2^{d_r(v)}\le2(3v+2)^K$ is polynomial in $v$. At the lengths $n=3v+r$ the ensemble $\mathcal E^K$ is $(\mathcal E_{d_r})^{+r}$, where $\mathcal E_{d_r}$ is the ensemble of Definition~\ref{def:flats} on $3v$ variables. By Lemma~\ref{lem:pad}(ii), $I$ yields an isolator $I_r$ in $\mathcal C$ with $\succI_{I_r}(\mathcal E_{d_r},3v)=\succI_I(\mathcal E^K,3v+r)$ for every $v$. Apply the reduction in Theorem~\ref{thm:io} to $I_r$ and $d_r$. Its distinguisher has polynomial size, so it needs the iO only against polynomial size, and it is a probabilistic polynomial-time algorithm if $I$ is one, because $d_r$ is computable in polynomial time. This gives a distinguisher $\mathcal D_r$ in $\mathcal C$ whose advantage against $G$ is $1-o(1)$ at every large $v$ with
\[
\succI_I(\mathcal E^K,3v+r)\ \ge\ \frac8{K\log_2(3v+r)},
\]
because at such $v$ the success of $I_r$ is at least $8/d_r(v)$.

\emph{Infinitely many lengths.} Suppose that $\succI_I(\mathcal E^K,n)\ge8/(K\log_2n)$ at all large $n$. Then $\mathcal D_0$ has advantage $1-o(1)$ at all large $v$, in particular at $v=\ell(k)$ for all large $k$, where $G$ is $G_k$ stretched to $2\ell(k)$ bits. The reduction of~\cite{HILL99} turns $\mathcal D_0$ into an inverter in $\mathcal C$ that inverts $f$ with probability $1/\poly(k)$ at all large $k$. This contradicts the choice of $f$. So the inequality of the theorem holds at infinitely many $n$.

\emph{All large lengths.} Now let $f$ be an OWF for $\mathcal C$, and suppose that $\succI_I(\mathcal E^K,n)\ge8/(K\log_2n)$ at infinitely many $n$. Some $r\in\{0,1,2\}$ occurs as $n\bmod3$ for infinitely many of these $n$, so $\mathcal D_r$ has advantage $1-o(1)$ at infinitely many $v$. These $v$ have infinitely many values of $k(v)$. At such a $v$, $\mathcal D_r$ distinguishes the output of $G_{k(v)}$, stretched to $2v$ bits, from uniform. So an inverter that tries the polynomially many $v$ with the same value $k=k(v)$, runs the reduction of~\cite{HILL99} on each, and checks its answers, inverts $f$ at length $k$ with probability $1/\poly(k)$, for infinitely many $k$. This contradicts the choice of $f$ again. So the inequality of the theorem holds at all large $n$.

\emph{The cases.} Either some io-OWF for $\mathcal C$ exists or none does, so exactly one hypothesis holds. The conclusions exclude each other, because the conclusion of case~1 gives an isolator in $\mathcal C$ with success at least $1/2$ on $\mathcal E^K$ at all large $n$.

\emph{The equivalences.} (a)$\Leftrightarrow$(b) is Theorem~1 of~\cite{HILNO23}. (b)$\Rightarrow$(c) is case~1. (c)$\Rightarrow$(d) holds with $\varepsilon=1$. For (d)$\Rightarrow$(e) take $K=\max\{16,\lceil8/\varepsilon\rceil\}$: for every padding size, $\mathcal E^K$ is a solved samplable ensemble with affine solution sets, and $8/(K\log_2n)\le\varepsilon/\log_2n$. For (e)$\Rightarrow$(b), if an io-OWF existed, then case~2 with a padding size $s\ge s_0$ and the constant $K$ of (e) would contradict (e). The same proof works for circuit families, without (a).
\end{proof}
So under iO there is no intermediate regime. If isolators in $\mathcal C$ reach success $8/(K\log_2n)$ on $\mathcal E^K$ at all large lengths, for one constant $K$ and every padding size, then they reach success $1-1/q$ on every solved ensemble. For uniform algorithms the success levels $\varepsilon/\log_2n$ on solved affine ensembles, $\Omega(1)$ and $1-1/\poly$, each required at all large lengths, are equivalent to one another, to the nonexistence of io-OWFs, and to average-case symmetry of information. Conjecture~C in its global form, and its converse, hold under iO.

The dichotomy has two limits. In case~2 an io-OWF bounds isolation at infinitely many lengths only; a bound at all large lengths needs an OWF that is hard at all large lengths. And with polynomially secure iO the equivalence stops at the scale $1/\log n$: thresholds $1/(\log n)^a$ with $a>1$ need the stronger security assumptions of Corollary~\ref{cor:io}.

\paragraph{One sampler at a time.} The non-trivial form of Conjecture~C concerns a single ensemble: symmetry of information on the distribution of the instance together with the sampler's coins should give isolation on that ensemble. This holds, with no obfuscation and no affine hypothesis, once the pair is taken in the right order. Let a solved sampler on $m=m(n)$ fair coins output $(H,w)=(g_n(r),w_n(r))$. We use the public-randomness convention of~\cite{HILNO23}: $\mathrm{pK}^t(u\mid v)$ is the least $k$ such that, with probability at least $2/3$ over a public random tape, some program of length $k$ prints $u$ within $t$ steps, given $v$ and the tape. The program may depend on the tape.

\begin{theorem}[Conjecture~C for one sampler]\label{thm:localC}
Suppose that for a sufficiently large polynomial time bound $t$ and a constant $c$, the inequality
\begin{equation}\label{eq:soi}
\mathrm{pK}^t(r,H)\ \ge\ \mathrm{pK}^t(r\mid H)+\mathrm{pK}^t(H)-c\log n
\end{equation}
holds with probability at least $\gamma(n)$ over the sampler's coins $r$, with $H=g_n(r)$. Then for every polynomial $q$ a uniform probabilistic polynomial-time algorithm finds a witness of $H$ with probability at least $\gamma(n)-1/q(n)$, at every large $n$ at which the hypothesis holds. Hence the ensemble is isolated with at least this probability. The same conclusion holds if~\eqref{eq:soi} is assumed for $(w,H)$ in place of $(r,H)$. The bound $t$ has to cover the coding bound in the proof, applied to the sampler: one run of the sampler together with the evaluation of an affine map on its coins.
\end{theorem}
\begin{proof}
\emph{A coding bound.} If a polynomial-time procedure with $M$ random bits outputs $x$ on auxiliary input $y$ with probability $\pi>0$, then $\mathrm{pK}^t(x\mid y)\le\log_2(1/\pi)+O(\log n)$ for every sufficiently large polynomial $t$. Indeed, let the public tape specify a random affine map from $\ell=\lceil\log_2(4/\pi)\rceil$ bits to $M$ bits. The images of the $2^\ell$ seeds are pairwise independent, so the number of seeds whose image makes the procedure output $x$ has mean at least $4$ and variance at most its mean, and with probability at least $3/4$ some seed works. A program records that seed, $n$ and $\ell$.

\emph{A counting bound.} Let $F_H=g_n^{-1}(H)$ and $P(H)=|F_H|2^{-m}$. For every tape the $2^k$ programs of length $k$ print at most $2^k$ strings, and a string of complexity $k$ is printed on at least $2/3$ of the tapes, so at most $(3/2)2^k$ strings have complexity exactly $k$. An instance $H$ of positive mass has $P(H)\ge2^{-m}$, so if $\mathrm{pK}^t(H)=k$ and $P(H)<2^{-k-D}$ then $k<m$. This uses no upper bound on $\mathrm{pK}^t(H)$. So the total mass of such instances is at most $(3/2)(m+1)2^{-D}$. With $D=\log_2(6(m+1)q)$ this shows that, except with probability $\xi=1/(4q)$ over $H$,
\begin{equation}\label{eq:count}
\mathrm{pK}^t(H)\ \ge\ \log_2(1/P(H))-O(\log(nq)).
\end{equation}

\emph{The search.} Printing the coins and running the sampler gives $\mathrm{pK}^t(r,H)\le m+O(\log n)$. With~\eqref{eq:soi} and~\eqref{eq:count} this gives, on a set of pairs of mass at least $\gamma-\xi$,
\[
\mathrm{pK}^t(r\mid H)\le\log_2|F_H|+d\log_2n
\]
for a constant $d$ depending on $q$. Let $\alpha_H$ be the fraction of $F_H$ satisfying this bound. Given $H$ the coins are uniform on $F_H$, so $\E_H\alpha_H\ge\gamma-\xi$. One trial chooses a length uniformly from $\{0,\dots,B\}$ with $B=m+\lceil d\log_2n\rceil$, a uniform program of that length and a fresh public tape, simulates the program for $t$ steps, and checks the printed coins by running the sampler. Each good $r$ is printed with probability at least
\[
\frac{2}{3(B+1)}\,2^{-\mathrm{pK}^t(r\mid H)}\ \ge\ \frac{2}{3(B+1)n^d|F_H|},
\]
and the events of printing distinct strings are disjoint, so a trial succeeds with probability at least $2\alpha_H/(3(B+1)n^d)$. Polynomially many trials fail with probability at most $\xi$ whenever $\alpha_H\ge\xi$, and $\Pr[\alpha_H\ge\xi]\ge\gamma-2\xi$. The total success is at least $\gamma-3\xi\ge\gamma-1/q$, and valid coins give a witness.

For $(w,H)$, the coding bound gives $\mathrm{pK}^t(w,H)\le\log_2(1/P(w,H))+O(\log n)$, where $P(w,H)$ is the mass of the pair, and so $\mathrm{pK}^t(w\mid H)\le\log_2(1/P(w\mid H))+d\log_2n$ on good pairs. Replace $1/|F_H|$ by $P(w\mid H)$ in the last display, sum over the good witnesses, and verify the printed witness with $H$. The same $B$ works because every positive joint mass is at least $2^{-m}$.
\end{proof}
If~\eqref{eq:soi} holds with probability $1-1/(2q)$ for one sampler, that sampler's ensemble is isolated with probability $1-1/q$. Applied to every sampler, this reproves Corollary~\ref{cor:C} without passing through one-way functions.

\begin{remark}[the order of the pair and a converse]\label{rem:order}
The object described given the circuit has to be the coins, or the witness. In the other order, the inequality
\[
\mathrm{pK}^t(H,r)\ \ge\ \mathrm{pK}^t(H\mid r)+\mathrm{pK}^t(r)-O(\log(nq))
\]
holds for \emph{every} sampler with probability $1-1/q$: $\mathrm{pK}^t(H\mid r)=O(\log n)$, $\mathrm{pK}^t(r)\le m+O(\log n)$, and every pair has mass $2^{-m}$, so the counting argument for~\eqref{eq:count} gives $\mathrm{pK}^t(H,r)\ge m-O(\log(nq))$. Under an injective OWF the affine ensemble of Corollary~\ref{cor:affineinj} therefore satisfies this reversed inequality and still defeats constant isolation. Nor does isolation of one sampler give~\eqref{eq:soi}: for an injective OWF $f$ the circuit $[f(x)=f(r)]$ is isolated by the identity map, while~\eqref{eq:soi} with high probability would invert $f$.

The proof of Theorem~\ref{thm:localC} gives more than a witness. A single unverified trial prints each typical tape $r$ with probability at least $1/\poly(n)$ times its conditional mass $1/|F_H|$. Conversely, if a uniform procedure $Q(H)$ does this on all pairs outside a set of mass $1/q$, then~\eqref{eq:soi} holds outside a set of mass $2/q$ for a suitable constant $c$ that depends on $q$: the coding bound gives $\mathrm{pK}^t(r\mid H)\le\log_2|F_H|+O(\log n)$ and $\mathrm{pK}^t(H)\le\log_2(1/P(H))+O(\log n)$, and counting gives $\mathrm{pK}^t(r,H)\ge m-O(\log(nq))$. So for one sampler, symmetry of information in the order~\eqref{eq:soi} is the ability to sample the coins of a typical instance to within a polynomial factor of their conditional distribution. The ability to output one witness does not in general provide this.
\end{remark}

\section{Open problems}\label{sec:open}
\begin{enumerate}
\item \emph{(B1) from general OWFs.} Is there a solved samplable ensemble that is hard to isolate beyond $1/\mathrm{polylog}(n)$, assuming only OWFs? Corollary~\ref{cor:superbits} needs a uniformly computable generator that is secure against nondeterministic distinguishers, and Theorem~\ref{thm:dtransfer} shows that some nondeterministic hardness of a samplable pair is necessary for any ensemble of the form $\Pi_t$. Section~\ref{sec:general} gives a positive answer for functions whose fiber sizes can be estimated (Proposition~\ref{prop:regular}), for arbitrary fibers under subexponential hardness with exponent above $1/2$ (Theorem~\ref{thm:subexp}), and from any OWF at success $1-N^{-\alpha}$ (Theorem~\ref{thm:high}). The case that remains is polynomial hardness with unknown fiber sizes, at success below $1-N^{-\alpha}$. A black-box separation in the style of~\cite{KSS00,Rudich88} would also be informative. A related question is whether Corollary~\ref{cor:superbits} can be based on Rudich's super-bit conjecture as stated, that is, whether a generator computed by nonuniform circuits can be used by a uniform sampler.
\item \emph{Affine ensembles without iO.} Corollary~\ref{cor:affineinj} solves this under injectivity at threshold $1/\log n$, and Theorem~\ref{thm:subexp} for arbitrary one-way functions under subexponential hardness. It remains open from general OWFs with polynomial hardness, and below $1/\log n$ from polynomial assumptions (Corollary~\ref{cor:superbits} needs the uniform super-bit assumption, Corollary~\ref{cor:io} needs iO). By the oracle of~\cite{PartII}, going below $1/\log N$ from one-way permutations needs a non-relativizing argument.
\item \emph{Symmetry of information.} Theorem~\ref{thm:localC} proves Conjecture~C for one sampler at a time. Open are the dichotomy of Theorem~\ref{thm:dichotomy} without iO, and whether the equivalences of Corollary~\ref{cor:highA} extend from success $1-N^{-\alpha}$ to lower thresholds.
\item \emph{Beyond menus.} Theorem~\ref{thm:menu} handles filters from a polynomial menu, uniformly. Which further information about $H$ can the filter use? The oracles of the companion paper~\cite{PartII} show that for unrestricted filters a uniform conclusion needs an argument that neither relativizes nor algebrizes, at every success level, and that the same holds for a nonuniform conclusion at thresholds $p(N)\to0$.
\item \emph{Unrestricted pruners.} Does $\AvgIso(p)$ imply $(\NP,\PSamp)\subseteq\HeurBPP$, or the easiness of promise-true search for circuits, for general pruners at success $1/\mathrm{polylog}$ or a constant? This is the subject of~\cite{PartII}.
\end{enumerate}

\section*{Use of AI tools}
Anthropic's Claude  drafted  most of the text of this paper, working from the author's research plan and earlier papers,suggested all the open problems and Theorem 4.1. Sections~\ref{sec:general} and~\ref{sec:menu}, Lemma~\ref{lem:dettransfer}, Corollary~\ref{cor:affineinj}, Theorem~\ref{thm:localC} and Remark~\ref{rem:order} are the author's; Claude checked them and wrote them into this paper. After review of earlier version, Claude wrote out the proof of Theorem~\ref{thm:subexp} in full, following the author's note, and restated with proofs the tools of Section~\ref{sec:io} that come from~\cite{BDobf}. The same review found a parameter error in an earlier proof of Theorem~\ref{thm:high}, which is corrected here. Several corrections, including the constant in Lemma~\ref{lem:count}, came from AI-assisted reviews of an earlier version. The author takes full responsibility for all content.

\end{document}